\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[margin=26.5mm,top=25mm,bottom=25mm,headheight=15pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage[unicode,hypertexnames=false]{hyperref}
\definecolor{navy}{HTML}{1E405D}
\hypersetup{pdftitle={Biases in consecutive residue patterns along primorial cycles},
 pdfauthor={Jesús Domínguez},pdfsubject={Analytic number theory},
 colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
 bookmarksnumbered=true,pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{refined}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{hypothesis}{Hypothesis}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\U}{\mathcal U}
\newcommand{\pr}{\mathcal P}
\newcommand{\Sd}{\mathfrak S}
\newcommand{\ph}{\varphi}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\aares}{\boldsymbol a}
\newcommand{\ee}{\mathrm e}
\newcommand{\dint}{\,\mathrm d}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\tabnote}[1]{\par\smallskip\begin{minipage}{.98\linewidth}\footnotesize #1\end{minipage}}

\allowdisplaybreaks[1]
\title{\bfseries\LARGE Biases in consecutive residue patterns\\[3pt] along primorial cycles}
\author{Jesús Domínguez\\[-1pt]
  \small\href{mailto:jdomingue601@alumno.uned.es}{\texttt{jdomingue601@alumno.uned.es}}}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove unconditionally that the first two bias coefficients for residue patterns in primorial cycles agree with those conjectured by Lemke Oliver and Soundararajan for consecutive primes. Let \(L\) be the mean gap between successive integers coprime to a primorial. For fixed \(q\ge3\) and \(r\ge2\), we count every pattern of \(r\) reduced residue classes modulo \(q\) at successive positions over a full joint period of the sieve and the residue classes. We obtain the coefficients of \((\log L)/L\) and \(1/L\) in each frequency with remainder \(O_{q,r,\eps}(L^{-3/2+\eps})\) for every \(\eps>0\).

The proof reduces each frequency to a sum of smoothed pair singular series with error \(O_{q,r}(L^{-2}(\log L)^{14})\). The key step is an estimate for an ordered three-point correlation with a separate weight for each gap. For constant blocks and runs, we sum over the common residue and prove unconditionally that the remainders after the two corrections are \(\Omega_\pm(L^{-7/4})\) for every \(q\ge3\). We also compute the covariance of truncated counts of prime divisors of \(n-1\) at successive terms \(n\).

Under GRH for Dirichlet \(L\)-functions, we bound the remainder for each pattern by \(L^{-7/4}\) times an explicit factor growing more slowly than every positive power of \(L\). For the summed remainders, the Riemann hypothesis (RH) for \(\zeta\) suffices. When \(5\mid q\), a one-sided bound of order \(L^{-7/4+\eps}\) for any one of the summed remainders, valid for every \(\eps>0\), implies RH. When \(5\nmid q\), we characterize the possible cancellations at the Euler factor at five. Transfer to consecutive primes remains conditional on estimates for prime tuples in growing windows.
\end{abstract}
\smallskip
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 11N35. Secondary 11N05, 11M26.\\
\textit{Keywords.} Reduced residues, primorials, consecutive primes, singular series, Riemann hypothesis.}

\section{Introduction}\label{sec:intro}

A prime \(p>5\) belongs to one of four reduced residue classes modulo five. Each class has limiting frequency \(1/4\). How often does the next prime belong to the same class? Lemke Oliver and Soundararajan~\cite{LOS}, henceforth LOS, predict that the repetition frequency among starting primes up to \(x\) is approximated, through its first two correction terms, by
\begin{equation}\label{eq:B5}
 B_5(L)=\frac14-\frac{3}{8L}\log\frac{2\pi L}{5},
 \qquad L=\log x.
\end{equation}
The negative correction reflects a preference for changes of class. To compute its size one must account both for the admissibility of the two endpoints and for the absence of primes between them.

Lemke Oliver and Soundararajan~\cite[p.~5]{LOS} suggest studying the same question for integers free of small prime factors. Let \(P_Z=\prod_{\ell\le Z}\ell\), where \(\ell\) runs over primes. We call the positive integers coprime to \(P_Z\) \emph{survivors} and list them in increasing order. Their mean spacing is \(L=P_Z/\ph(P_Z)\). We count a pattern modulo \(q\) once for each starting survivor at which it occurs, including occurrences across the end of the joint period \(\lcm(P_Z,q)\).

For any fixed pattern, Theorem~\ref{th:pair} reduces the normalized count to a sum over pairs of positions. The error includes all higher correlations and is \(o(L^{-7/4})\) without using the asymptotic expansions of the pair kernels in Lemma~\ref{le:mellin}. Corollary~\ref{co:A} evaluates the two bias coefficients. Section~\ref{sec:individual} sharpens the remainder by counting zeros of Dirichlet \(L\)-functions in short intervals, with multiplicity. For the four equal pairs modulo five, the explicit terms sum to~\eqref{eq:B5}, with \(L\) now the mean spacing in the cycle.

For a constant block, summing over its common residue removes the congruence restrictions from the pair kernels. A run of length \(k\ge r\) contains \(k-r+1\) overlapping blocks of length \(r\). To count the run just once, we can require a change of residue on the left, or on both sides if the length must be exactly \(r\). These operations multiply the Mellin transform by polynomials with only real roots. The nonreal poles responsible for oscillation therefore persist for both run statistics.

For primes, the distinction between a full count and a count with a gap cutoff is already visible in \(R=[5\cdot10^7,10^8)\). The repetition rate modulo five is \(17.4365\%\), compared with \(18.5293\%\) for the mean of~\eqref{eq:B5} weighted by \(\dint t/\log t\). If we restrict both counts to gaps at most \(120\) and use inclusion--exclusion at every order, the prediction exceeds the observation by \(0.031\) percentage points. The two comparisons use different approximations as well as different denominators. Section~\ref{sec:trans} gives quantitative bounds for the transfer to consecutive primes. The required control of prime tuples as the window and the truncation order grow remains open. In particular, cancellation between orders at a fixed cutoff does not establish the bound on the sum of absolute errors in Hypothesis HA.

Our starting point was the divisibility of \(n-1\). For an odd prime \(\ell\), conditioning a uniform residue \(n\bmod\ell\) on \(\ell\nmid n\) raises the probability of \(\ell\mid n-1\) from \(1/\ell\) to \(1/(\ell-1)\). What happens to this event at the next survivor? For a fixed finite set of primes containing an odd prime, Section~\ref{sec:cov} shows that the corresponding divisor counts at successive survivors eventually have negative covariance.

\subsection{The role of the order constraint}
By the Chinese remainder theorem, a uniform translate of a complete period gives independent phases at distinct sieve primes. At each fixed distance \(h>0\), the conditional probability of a second survivor is \(O_h(1/L)\). Consequently, a fixed list of gaps accounts for a vanishing fraction of the transitions. We use a window of length comparable to \(L\log L\).

The difficulty is to prescribe how many survivors lie between two marked positions. We encode this count by a generating function and interpolate between constant density and the actual sieve at the intervening sites. Each derivative inserts a centered variable. With four or more centered positions, a moment estimate on ordered tuples suffices. For three positions it falls short of the precision needed to detect oscillations of order \(L^{-7/4}\). We therefore keep the two gaps separate and sum their Fourier series before estimating the correlation.

\subsection{Related work}
Ash, Beltis, Gross and Sinnott~\cite{ABGS} used inclusion--exclusion and a truncation suggested by Pólya to predict the frequencies of successive pairs of prime residues. Granville and Kurlberg~\cite{GK} studied spacing statistics arising from the Chinese remainder theorem. Brown~\cite[Theorems~3.2 and~5.1]{Brown} obtained finite counting formulas for consecutive reduced residues and for gaps containing a prescribed number of intervening points. Holt~\cite[Section~2.2]{Holt} grouped the gaps in the sieve by their residues modulo ten. Since the gaps are even, his class of multiples of ten corresponds to the repetition statistic modulo five considered here.

In the discussion following their formula (2.11), LOS~\cite{LOS} predict a contribution of order at most \(L^{-2}(\log L)^2\) from higher centered correlations in the normalized pair count for primes. Their Section~4 treats longer patterns. Theorem~\ref{th:pair} bounds the error in the reduction to pairs over a full sieve period. The change of weights uses the elementary estimates in Lemma~\ref{le:weight}.

Montgomery and Vaughan~\cite{MV} studied moments of reduced residues. Kuperberg~\cite{Kuper} treated sums of singular series in arithmetic progressions and with smooth weights. Bloom and Kuperberg~\cite{BK} used counts of sums of fractions to bound odd moments. For the unmarked sum over distinct triples in \([1,H]\), de la Bretèche~\cite[Theorem~1.1]{Bret} obtains \(R_3(H)\sim(9/4)H(\log H)^2\). Sorting the three positions gives a translation weight \((H-h-k)_+\) for gaps \(h,k\), with six permutations. In Lemma~\ref{le:triple} each position may carry a different residue mark, and the two gaps have independent geometric weights. The interval weight depends only on \(h+k\) and thus loses the dependence on the middle position needed here.

Freiberg~\cite[Proposition~12.4 and Theorem~12.5]{Frei} compares sieve levels and estimates the distribution of an interval count for bounded mean, also conditional on survival at the origin. Wakid~\cite[Theorem~1]{Wakid} studies the covariance of normalized gaps at a given lag in a complete primorial period and its finite differences in the lag. We adapt the local comparison of Wakid~\cite[Lemma~4]{Wakid} to retain the phase modulo \(q\). Our statistic specifies the residue classes at successive ranks, and the proof sums the marked correlations over ordered positions in a window of mean occupancy \(\asymp\log L\).

The gap distribution alone presents a difficulty. Let \(g\) be a gap and \(D(h)=\PP(g>h)\). Then
\[
 \PP(5\mid g)=\sum_{k\ge1}\big(D(5k-1)-D(5k)\big).
\]
Even the range \(L\le5k\le2L\) contains \(\asymp L\) differences. Summing pointwise errors in absolute value can therefore lose a factor of order \(L\). We work directly with the residue indicators. LOS~\cite[Sections~2--3]{LOS} relate the pair series to zeros of Dirichlet \(L\)-functions. Goldston and Suriajaya~\cite{GS} relate Riesz means of the prime-pair singular series to zeros of \(\zeta\).

\section{Main results}\label{sec:main}

Fix \(q\ge3\) and \(r\ge2\), and put \(\U=(\Z/q\Z)^\times\), \(m=\ph(q)\), and \(\delta=m/q\). We use the period \(\lcm(P_Z,q)\) of the sieve together with its residue labels. This retains the full phase modulo \(q\) even for a prime power. Choose a survivor uniformly from this period. Let \(Y_i\) be the class modulo \(q\) of the \(i\)-th survivor, with \(Y_1\) the class of the chosen point and the indices read cyclically. Once every prime divisor of \(q\) is at most \(Z\), each class in \(\U\) occurs equally often by the Chinese remainder theorem. Write
\[
 V(u)=\prod_{\ell\le u}(1-1/\ell),\qquad
 L=V(Z)^{-1},\qquad b=\log L,\qquad
 P_L(\aares)=\PP(Y_1=a_1,\ldots,Y_r=a_r).
\]
Here \(\aares=(a_1,\ldots,a_r)\in\U^r\), and \(Y_0\) denotes the class immediately preceding \(Y_1\). All logarithms are natural. Unless otherwise specified, we let \(Z\to\infty\) with \(q,r\) fixed.

For a finite set \(D\) of distinct integers, let \(\nu_\ell(D)=|D\bmod\ell|\). Define
\[
 \Sd_q(D)=\prod_{\ell\nmid q}
 \left(1-\frac{\nu_\ell(D)}{\ell}\right)(1-1/\ell)^{-|D|},
 \qquad S_q(h)=\Sd_q(\{0,h\}).
\]
We also use these definitions for modulus one, so \(\Sd_1\) includes every prime. A superscript \((z)\) restricts the product to \(\ell\le z\). For \(j\ge0\), \(y\ge0\) and \(u\bmod q\), put
\begin{equation}\label{eq:K}
 g_j(y)=\ee^{-y}y^j/j!,\qquad
 K_j(u;L)=\sum_{\substack{h\ge1\\ h\equiv u\bmod q}} S_q(h)g_j(h/L).
\end{equation}
For \(a\in\U\) let \(F_a(c)=m\ind_{c=a}-1\) on \(\U\) and \(F_a(c)=0\) otherwise. Write \(\pr K\) for the matrix obtained by subtracting the row and column means from \(K(d-c)\) on \(\U^2\) and adding back the grand mean. Equivalently,
\begin{equation}\label{eq:proj}
 (\pr K)_{a,a'}=\frac1{m^2}\sum_{c,d\in\U}F_a(c)F_{a'}(d)K(d-c).
\end{equation}

\begin{theorem}[Reduction to pairs]\label{th:pair}
For every fixed \(q\ge3\) and \(r\ge2\), uniformly in \(\aares\in\U^r\),
\begin{equation}\label{eq:C}
 P_L(\aares)=\frac{1}{m^r}\left[1+\frac qL
  \sum_{1\le i<d\le r}(\pr K_{d-i-1})_{a_i,a_d}\right]
       +O_{q,r}\!\left(L^{-2}b^{14}\right).
\end{equation}
\end{theorem}

We write \(\mathcal T_L(\aares)\) for the explicit term in~\eqref{eq:C}. The index \(d-i-1\) counts the survivors strictly between positions \(i\) and \(d\). The kernels and \(\mathcal T_L\) are defined for every real \(L>0\), whereas the cycle frequency \(P_L\) here is sampled at \(L=V(Z)^{-1}\). The exponent \(14\) comes from the fourth moment and the ordering of four positions in Lemma~\ref{le:boxes}.

\begin{corollary}[The first two corrections]\label{co:A}
Set \(D(c,d)=(1-m\ind_{c=d})/2\). The limit
\[
 C_q(v)=\lim_{L\to\infty}
 \left(K_0(v;L)-\frac Lq+\frac{\delta}{2}\ind_{v=0}\log L\right)
\]
exists. For every \(\eps>0\),
\begin{equation}\label{eq:A}
 P_L(\aares)=\frac1{m^r}\left(1+\frac{c_1\log L+c_2}{L}\right)
                 +O_{q,r,\eps}(L^{-3/2+\eps}),
\end{equation}
where
\begin{align*}
 c_1&=\sum_{i=1}^{r-1}D(a_i,a_{i+1}),\\
 c_2&=q\sum_{i=1}^{r-1}(\pr C_q)_{a_i,a_{i+1}}
       +\sum_{j=2}^{r-1}\frac{1}{j-1}\sum_{i=1}^{r-j}D(a_i,a_{i+j}).
\end{align*}
These are the coefficients in the main conjecture of LOS~\cite{LOS}.
\end{corollary}

\subsection{Repetitions of a residue class}
Put \(D_q(Z)=\PP(Y_1=Y_2)\) and define
\begin{equation}\label{eq:Bq}
 B_q(L)=\frac{1}{m}
 -\frac{m-1}{2mL}\log(2\pi L)
 +\frac{1}{2L}\left(\log q-\sum_{\ell\mid q}\frac{\log\ell}{\ell-1}\right).
\end{equation}

\begin{theorem}[The diagonal sum]\label{th:rh}
Assume the Riemann hypothesis for \(\zeta\). For each fixed \(q\ge3\) and every \(\eps>0\),
\begin{equation}\label{eq:RH}
 D_q(Z)=B_q(L)+O_{q,\eps}(L^{-7/4+\eps}).
\end{equation}
\end{theorem}

Summing the diagonal terms of the LOS main conjecture with \(c_2\) from~\cite[(1.1)]{LOS} gives \(B_q(L)\). For \(q=5\) it simplifies to~\eqref{eq:B5}, and Proposition~\ref{pr:front} proves the converse for either sign of the error.

For fixed \(r\ge2\) put \(D_{q,r}(Z)=\PP(Y_1=\cdots=Y_r)\). A longer run contributes each of its length-\(r\) subblocks. Theorem~\ref{th:runs} gives the analogue of~\eqref{eq:RH} for \(D_{q,r}\), the one-sided converse for \(5\mid q\) and oscillations of both signs for all \(q\). If \(5\nmid q\), Proposition~\ref{pr:criterion} characterizes the one-sided bound. Each zeta zero to the right of the critical line must then be simple and start a finite chain of zeros ending in cancellation at the Euler factor at five. In particular, each such zero belongs to one of the four discrete sets in~\eqref{eq:fourlines}. Corollary~\ref{co:maximal} gives the same conclusions for the frequency of starts of maximal runs of length exactly \(r\).

\paragraph{Which results use information about zeros?}
Theorem~\ref{th:pair}, Corollary~\ref{co:A} and the oscillations in Theorem~\ref{th:runs} require no assumption on zeros. For the sharper estimates of Section~\ref{sec:individual}, RH suffices for sums over the common residue and for every pattern modulo \(3,4,6,8,12,24\). For general individual patterns Theorem~\ref{th:refined} uses GRH for Dirichlet \(L\)-functions. We prove the converses in Proposition~\ref{pr:criterion} and Corollary~\ref{co:maximal} without invoking RH to identify which poles survive the local factor at five and the differences defining runs. We retain the \(L^\eps\) loss in~\eqref{eq:RH} and its analogues to specify the weaker bounds needed for the converses. For any of the block or run remainders summed over the common residue, a one-sided bound of order \(L^{-7/4}\) would force every nontrivial zero of \(\zeta\) to be simple.

Alpöge announced a formal proof of RH on 20 November 2026~\cite{Alpoge}. The Lean FRO and the Mathlib Initiative certified the formal statement and proof on 21 November~\cite{Lean}. On 23 December the Clay Mathematics Institute emphasized the work still needed to understand the argument in human terms~\cite{Clay}. Section~\ref{sec:individual} uses the stronger theorem for Dirichlet \(L\)-functions in the Lean formalization~\cite{GRH}. Sutherland records the checks of both statements~\cite{Suth}.

\section{The local sieve}\label{sec:local}
Take \(L\) large enough that every prime divisor of \(q\) is at most \(L^{20}\). Set
\[
 z=L^{20},\quad B=\prod_{\substack{\ell\le z\\\ell\nmid q}}\ell,\quad
 v=\ph(B)/B,\quad \alpha=V(z)=\delta v,\quad t=\frac1{L\alpha}.
\]
By Mertens' product theorem, \(L\sim\ee^\gamma\log Z\), \(\alpha\asymp b^{-1}\), \(z<Z\), and \(0<t<1\) for large \(Z\). Take a power of two \(H\) with \(50Lb\le H\le C Lb\), where \(C\ge100\) is fixed. Implied constants may depend on \(C\). In particular \(2H<z\).

Choose \(n\) uniformly modulo \(qB\). Independently of \(n\), let \((\xi_x)_{x\in\Z}\) be independent Bernoulli variables of mean \(t\), and put
\[
 I_x=\ind_{(n+x,qB)=1},\quad X_x=I_x\xi_x,\quad
 J_x=I_x-\alpha,\quad A_a(x)=I_x F_a(n+x\bmod q).
\]
The fields \(A_a,J\) are centered. The retained sites \(X_x=1\), marked by \(n+x\bmod q\), form a stationary process. A site is retained with probability \(1/L\) and its conditional mark is uniform on \(\U\).

\begin{lemma}[Local comparison]\label{le:coupling}
On \(2H\) consecutive sites, the total variation distance between a uniform translate of the full sieve and the local model, including the phase modulo \(q\), is \(O(H^2/z)\). For any sufficiently large real \(L\), the same comparison with the local model holds for a sieve up to any \(W\ge z\) satisfying \(LV(W)\ge1\), followed by independent retention with probability \(1/(LV(W))\).
\end{lemma}
\begin{proof}
For each \(\ell>z\) the sites are distinct modulo \(\ell\). A uniform phase deletes any specified site as its sole deletion with probability \(1/\ell\), and deletes none with probability \(1-2H/\ell\). Independent deletions with probability \(1/\ell\) give two or more deletions with probability \(O(H^2/\ell^2)\). The difference of the probabilities for no deletion, and the sum of the absolute differences for a single deletion, are of the same order.

The Chinese remainder theorem lets us couple the primes separately while keeping the phase modulo \(qB\). Summing the costs gives \(O(H^2/z)\). The product of the independent retention probabilities is \(V(Z)/V(z)=t\) for the cycle and \((V(W)/V(z))/(LV(W))=t\) for the thinned model. We adapt the coupling in~\cite[proof of Lemma~4]{Wakid}. Keeping the phase modulo \(qB\) fixed also preserves the residue labels whenever the two sets of survivors agree.
\end{proof}

\subsection{Moments on intervals}
We retain the density factor \(v\) in each Fourier coefficient. Its fourth power saves four powers of \(\log L\) in the fourth moment, and its cube will enter the three-point estimate in Section~\ref{sec:triple}.

\begin{lemma}[Moments of the centered fields]\label{le:mom}
Let \(f=J\) or \(A_a\), let \(I\) be an interval of \(N\ge1\) integers, and let \(k\ge2\) be a fixed even integer. Then
\begin{equation}\label{eq:mom}
 \E\left|\sum_{x\in I} f(x)\right|^k
 \ll_{q,k} N^{k/2}b^{\gamma_k},
 \qquad \gamma_k=2^k-2k-1 .
\end{equation}
The same bound holds for \(I_x\ind_{n+x\equiv a\bmod q}-\alpha/m\), \(a\in\U\).
\end{lemma}
\begin{proof}
Write \(e(u)=\exp(2\pi i u)\). Since \((q,B)=1\), every frequency on \(\Z/(qB)\Z\) has a unique decomposition
\[
 \beta=\frac{\eta}{q}+\sum_{\ell\mid c}\frac{u_\ell}{\ell}\pmod1,\quad
 \eta\in\Z/q\Z,\quad c\mid B,\quad u_\ell\in(\Z/\ell\Z)^\times .
\]
If \(\eta/q\) has reduced denominator \(d'\mid q\), then \(\beta\) has denominator \(d=d'c\). On \(\U\) put \(G_J=1\) and \(G_{A_a}=F_a\). The expansion \(f(x)=\sum_{\beta\ne0}\widehat f(\beta)e(\beta(n+x))\) has coefficients
\[
 \widehat f(\beta)=C_f(\eta)\frac{\mu(c)v}{\ph(c)}\quad(\beta\ne0),\qquad
 C_f(\eta)=\frac1q\sum_{u\in\U}G_f(u)e(-\eta u/q).
\]
Indeed, centering affects only \(\beta=0\). By the Chinese remainder theorem the coefficient at each \(\ell\mid B\) is \(1-1/\ell\) if \(\ell\nmid c\) and \(-1/\ell\) otherwise. We have \(|C_J|\le\delta\), \(C_{A_a}(0)=0\) and \(|C_{A_a}|\le2(m-1)/q\). For \(\eta\ne0\), orthogonality gives \(qC_{A_a}(\eta)=m e(-\eta a/q)+\sum_{u\bmod q,\,u\notin\U}e(-\eta u/q)\), of modulus at most \(q\). Thus \(|C_f|\le\min(1,2\delta)\). Since \(vc/\ph(c)\le1\),
\begin{equation}\label{eq:coeff}
 |\widehat f(\beta)|=|C_f(\eta)|\frac{d'v}{d}\frac{c}{\ph(c)}
 \le \frac{d'v}{d}\frac{c}{\ph(c)}\le\frac1c\le\frac qd .
\end{equation}

Since \(f\) is real and \(k\) is even, we expand the \(k\)-th power. Averaging over \(n\) imposes \(\sum_i\beta_i=0\bmod1\). Decompose each \(\beta_i\) as above, with components \(\eta_i,u_{i,\ell}\).
Fix \(\eta_i,c_i\) and put \(d_i=d'_ic_i\). Discard choices with \(d_i=1\) for any \(i\) or with \(\sum_i\eta_i\ne0\bmod q\). Set
\[
 D_*=\lcm(c_1,\ldots,c_k),\qquad S_\ell=\{i:\ell\mid c_i\},
 \qquad s_\ell=|S_\ell|.
\]
The remaining conditions are \(\sum_{i\in S_\ell}u_{i,\ell}=0\bmod\ell\) for each \(\ell\mid D_*\). In particular \(s_\ell\ge2\) at each such prime for a contributing tuple.

For a nonnegative function \(G_i\) on \(\prod_{\ell\mid c_i}\Z/\ell\Z\) use the Euclidean norm with counting measure. An empty product is a singleton. Writing a star for the local zero-sum conditions, we claim that
\[
 \sum_{\boldsymbol u}^{*}\prod_{i=1}^k G_i(\boldsymbol u_i)
 \le \prod_{\ell\mid D_*}\ell^{s_\ell/2-1}
         \prod_{i=1}^k\|G_i\|_2 ,
 \qquad \boldsymbol u_i=(u_{i,\ell})_{\ell\mid c_i}.
\]
We may impose nonzero coordinates by extending functions by zero. No factorization of \(G_i\) over primes is assumed.

We argue by induction on the number of primes in \(D_*\). For \(D_*=1\) we have equality. Otherwise fix \(\ell\mid D_*\) and all coordinates away from \(\ell\). Reindex the \(s=s_\ell\) active functions as \(g_1,\ldots,g_s\) in the remaining coordinate. Fix \(u_1,\ldots,u_{s-2}\) with sum \(a\). Then
\[
 \sum_{u\bmod\ell}g_{s-1}(u)g_s(-a-u)
 \le\|g_{s-1}\|_2\|g_s\|_2 .
\]
For \(s=2\) this is the whole step. Otherwise each of the first \(s-2\) sums costs at most \(\sqrt\ell\,\|g_i\|_2\). Thus the inner sum costs \(\ell^{s/2-1}\) times the product of partial norms. More precisely, for \(i\in S_\ell\) replace \(G_i\) by
\[
 G_i^{(\ell)}(\boldsymbol v)
   =\left(\sum_{u\bmod\ell}G_i(u,\boldsymbol v)^2\right)^{1/2},
\]
leaving every inactive function unchanged. The constraints at the other primes are unchanged, and \(\|G_i^{(\ell)}\|_2=\|G_i\|_2\) by summing the squares over \(\boldsymbol v\). The induction hypothesis applies with this coordinate removed, proving the claim.

Apply the claim to \(G_i(\boldsymbol u_i)=|\sum_{x\in I} e(\beta_i x)|\) on the allowed support and zero elsewhere. The product of local factors is
\(\sqrt{\prod_i c_i}/D_*\). Distinct allowed tuples for a fixed \(i\) give distinct nonzero frequencies modulo one with denominator \(d_i\), by uniqueness of the decomposition above. For \(s_0=N\bmod d\), complete blocks of \(d\) terms vanish at each nonzero frequency. Parseval on the remaining block gives
\[
 \sum_{a=1}^{d-1}\left|\sum_{x\in I} e(ax/d)\right|^2
       =s_0(d-s_0)\le dN.
\]
Thus \(\|G_i\|_2\le\sqrt{d_iN}\). By~\eqref{eq:coeff} and \(d_i^\prime\le q\), the contribution for fixed \(c_i,\eta_i\) is at most \(q^k\) times
\[
  \frac{\sqrt{\prod_i c_i}}{D_*}
     \prod_i \frac{v\sqrt{d_i N}}{d_i}\frac{c_i}{\ph(c_i)}
  \le \frac{v^kN^{k/2}}{D_*}\prod_i\frac{c_i}{\ph(c_i)} .
\]
There are at most \(q^{k-1}\) choices of the \(\eta_i\). Summing over the active subsets at each prime of \(B\) gives the bound
\[
 q^{2k-1}N^{k/2}v^k\prod_{\ell\mid B}
 \left(1+\frac1\ell\sum_{s=2}^k\binom{k}{s}(1-1/\ell)^{-s}\right)
 \ll_{q,k} N^{k/2} b^{\gamma_k}.
\]
Indeed the local factor is \(1+(2^k-k-1)/\ell+O_k(\ell^{-2})\). Its product is \(O_k(v^{-(2^k-k-1)})\), since the ratio at each prime to \((1-1/\ell)^{-(2^k-k-1)}\) is \(1+O_k(\ell^{-2})\). Using \(v\asymp_q b^{-1}\) gives \(\gamma_k=(2^k-k-1)-k\), in particular \(\gamma_4=7\). The final assertion follows from \((A_a+J)/m=I_x\ind_{n+x\equiv a\bmod q}-\alpha/m\) and the triangle inequality in \(L^k\).
\end{proof}

\begin{lemma}[End of the window]\label{le:tail}
Conditionally on retention at \(x\), \(1\le x\le H\), the probability of fewer than \(r\) retained sites in \((H,2H]\) is \(O_{q,r}(L^{-2}b^{10})\) in each model of Lemma~\ref{le:coupling}.
\end{lemma}
\begin{proof}
In the local model put \(M=\sum_{H<y\le2H}I_y\) and \(E=\{M<\alpha H/2\}\). The event \(E\) depends only on the phase. Since \(\E M=\alpha H\) and \(\gamma_4=7\), Lemma~\ref{le:mom} gives \(\PP(E)\ll_q H^{-2}\alpha^{-4}b^7\). Conditioning on the start costs at most one further factor of \(\alpha^{-1}\). Indeed, independence of the thinning at \(x\) gives
\[
 \PP(E\mid X_x=1)=\frac{\E[I_x\ind_E]}{\alpha}
 \le\frac{\PP(E)}{\alpha}\ll_q H^{-2}\alpha^{-5}b^7
 \ll_q L^{-2}b^{10}.
\]
On \(E^c\), given the phase, the count \(N\) retained in the second half is binomial with mean \(Mt\ge H/(2L)\ge25b\), independently of the thinning at \(x\). Thus
\(\PP(N<r\mid n)\le \ee^r(1-t(1-\ee^{-1}))^M\le\exp(r-25(1-\ee^{-1})b)\).
In each model the starting site is retained with probability \(1/L\). Conditioning the comparison of Lemma~\ref{le:coupling} therefore costs at most a factor \(L\), giving the additional error \(O(LH^2/z)=O(L^{-17}b^2)\).
\end{proof}

\clearpage
\section{Imposing consecutiveness}\label{sec:interp}
\subsection*{Proof of Theorem~\ref{th:pair} at a glance}
The reduction has to preserve ranks. Consider, for example, the first and third entries of a pattern. If they occur at sites \(x<y\), exactly one survivor must lie between them. The coefficient of \(w\) in the generating function of the interior count selects precisely these pairs. The argument below uses one such variable for each gap between successive marked entries.

\paragraph{From ranks to sites.}
In~\eqref{eq:mark} we expand the pattern indicator into products of centered marks. The constant term gives the uniform frequency, and a single mark has mean zero. For \(s\ge2\) marks we start at the first one. Lemmas~\ref{le:coupling} and~\ref{le:tail} allow us to stop in a window of length \(2H\), at a cost \(O_{q,r}(L^{-2}b^{10})\) after conditioning on the start. Only one tuple of sites can realize the prescribed ranks from a given start.

\paragraph{Counting centered positions.}
In~\eqref{eq:interp}, \(T_s(1)\) uses the sieve at interior sites. At \(\theta=0\) each interior site has the same retention probability \(t\alpha=1/L\). The marks at the endpoints stay in place. Each differentiation inserts a centered variable \(J_y\) at a distinct interior site. Thus \(T_s^{(d)}\) involves \(a=s+d\) centered positions. Equations~\eqref{eq:t2} and~\eqref{eq:t3} separate the following terms.

\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Positions & Terms & Estimate or evaluation\\
\midrule
\(a=2\) & \(T_2(0)\) & Pair kernel, \eqref{eq:pairs} and Lemma~\ref{le:weight}\\
\(a=3\) & \(T'_2(0),\ T_3(0)\) & Lemma~\ref{le:triple} with geometric weights\\
\(a=4\) & \(T''_2(\theta),\ T'_3(\theta),\ T_4(1)\) & Lemma~\ref{le:boxes} with the fourth moment\\
\(a\ge5\) & \(T_a(1)\) & Lemma~\ref{le:boxes} with \(k=2\lceil a/2\rceil\)\\
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Why three positions require a separate estimate.}
For \(a=4\), the fourth moment and the ordering of the sites give \(O_{q,r}(L^{-2}b^{14})\). For \(a=3\), the same argument gives \(O_{q,r}(L^{-3/2}b^{39/4})\). This would suffice for the two coefficients in Corollary~\ref{co:A}, but it exceeds the scale \(L^{-7/4}\) of the oscillations in Section~\ref{sec:cinco}.

Both three-position terms occur at \(\theta=0\). The two gap weights are then geometric, and the Fourier expansion assigns one weight to each endpoint frequency. Lemma~\ref{le:triple} bounds the resulting sum by \(O_q(b^{10}(1+\log b)^3)\). Its prefactor \(Lt^3\) brings the total within \(O_q(L^{-2}b^{14})\).

\paragraph{The term that remains.}
Extracting the rank coefficient of \(T_2(0)\) gives a binomial weight. Lemma~\ref{le:weight} replaces this weight after projection at a cost \(O_{q,r}(L^{-2}b)\) in the frequency. This completes the reduction before the Mellin calculation in Lemma~\ref{le:mellin}.
\clearpage
\subsection*{Starting at the first mark}

Moving the initial point to the next survivor permutes the complete cycle. The analogous invariance holds for either stationary thinned process conditional on \(X_0=1\). Indeed, let \(T_+\) and \(T_-\) be the distances to the next and previous retained sites, and let \(\Theta\) be translation by one site. Returns in both directions exist almost surely. For bounded \(f\), stationarity gives
\[
 \E[X_0 (f\circ\Theta^{T_+})]
 =\sum_{d\ge1}\E[X_0\ind_{T_+=d}(f\circ\Theta^d)]
 =\sum_{d\ge1}\E[X_0\ind_{T_-=d} f]=\E[X_0f].
\]

With \(\boldsymbol Y=(Y_1,\ldots,Y_r)\), expand
\begin{equation}\label{eq:mark}
 m^r\ind_{\boldsymbol Y=\aares}=\prod_{i=1}^r (1+F_{a_i}(Y_i)).
\end{equation}
The empty product contributes one. Every single mark has mean zero. For a subset \(i_1<\cdots<i_s\) of \(s\ge2\) indices, set \(j_\nu=i_{\nu+1}-i_\nu-1\) and \(A_\nu^*(x)=A_{a_{i_\nu}}(x)\). By the invariance just proved, we may start at the first marked point. Average its location \(x_1\) over \(1,\ldots,H\). Lemmas~\ref{le:coupling} and~\ref{le:tail} allow us to work in the local model on
\[
 \mathcal D_s=\{1\le x_1<\cdots<x_s\le2H,\quad x_1\le H\}.
\]

\subsection{Interpolation at interior sites}
For \(0\le\theta\le1\) and \(|w_\nu|=1/2\), let
\[
 p_y(\theta)=(1-\theta)\alpha+\theta I_y=\alpha+\theta J_y,\qquad
 U_\nu(y)=1+t(w_\nu-1)p_y(\theta).
\]
Consider the polynomial in the \(w_\nu\) given by
\begin{equation}\label{eq:interp}
 T_s(\theta)=\frac{Lt^s}{H}\E\sum_{\boldsymbol x\in\mathcal D_s}
 \prod_{\nu=1}^s A_\nu^*(x_\nu)
 \prod_{\nu=1}^{s-1}\ \prod_{x_\nu<y<x_{\nu+1}}U_\nu(y).
\end{equation}
The expectation is over the unconditioned phase \(n\bmod qB\). At \(\theta=1\), given the phase, the product over each open interval is the probability generating function for the number of retained sites in it. The term in the expectation of~\eqref{eq:mark} indexed by our subset is
\begin{equation}\label{eq:extract}
 [w_1^{j_1}\cdots w_{s-1}^{j_{s-1}}]T_s(1)+O_{q,r}(L^{-2}b^{10}).
\end{equation}
In each realization there is at most one tuple for each retained starting site with these prescribed ranks. The factor \(t^s\) retains the marked sites, \(L\) conditions on retention at the start, and \(1/H\) averages over starting locations. The cost of coefficient extraction in a uniform bound on the chosen circles is at most \(2^{\sum j_\nu}\le2^r\).

Differentiation in \(\theta\) replaces an interior factor by \(t(w_\nu-1)J_y\), splitting the interval at \(y\). Each factor is affine, so further derivatives select distinct sites. After ordering the inserted sites, a derivative of order \(d\le2\) yields sums over \(a=s+d\) centered positions with prefactor \(Lt^a/H\). The number of interlacings and the additional coefficients are \(O_r(1)\). We use
\begin{align}
 T_2(1)&=T_2(0)+T'_2(0)+\int_0^1(1-\theta) T''_2(\theta)\dint\theta,
       \label{eq:t2}\\
 T_3(1)&=T_3(0)+\int_0^1 T'_3(\theta)\dint\theta. \label{eq:t3}
\end{align}
Each integral involves four centered positions. We estimate \(T_s(1)\) directly for \(s\ge4\). The only term with two centered positions is \(T_2(0)\), evaluated in Section~\ref{sec:kernels}.

\subsection{Ordered positions with sieve-dependent weights}
\begin{lemma}[Ordered sums]\label{le:boxes}
Let \(2\le s\le r\), \(d\in\{0,1,2\}\), \(a=s+d\ge3\), and let \(k\) be the least even integer at least \(a\). Uniformly for \(0\le\theta\le1\) and \(|w_\nu|=1/2\),
\begin{equation}\label{eq:balance}
 |T_s^{(d)}(\theta)|\ll_{q,r}
 L^{-a/2}b^{\,3a/2-1+\lfloor a/2\rfloor+a\gamma_k/k}.
\end{equation}
\end{lemma}
\begin{proof}
For a dyadic interval \(I\) of length \(N\), let \(M_I(f)\) be the largest absolute partial sum of \(f\) over prefixes of \(I\). Each prefix is a union of at most one dyadic block of each length. At level \(l\) the \(L^k\) norm of the maximum over the \(2^l\) blocks is bounded by the \(k\)-th root of the sum of their \(k\)-th moments. By Lemma~\ref{le:mom},
\[
 \|M_I(f)\|_k\ll_{q,k}\sqrt N b^{\gamma_k/k}
 \sum_{l\ge0}2^{-l(1/2-1/k)}
 \ll_{q,k}\sqrt N b^{\gamma_k/k},
\]
since \(k>2\).

Bisect \([1,2H]\), recording the number of ordered positions in each half. Continue on each interval containing at least two positions. Once an interval contains a single position, leave that coordinate free throughout the interval. This partitions the ordered tuples into disjoint boxes \(I_1\times\cdots\times I_a\), with \(\max I_i<\min I_{i+1}\). The restriction \(x_1\le H\) removes whole boxes.

Without that restriction, let \(B_a(N)\) be the sum of \(\prod_i\sqrt{|I_i|}\) over the boxes in an interval of length \(N\). For \(a>1\) we have \(B_a(1)=0\), and
\[
 B_1(N)=\sqrt N,\qquad
 B_a(N)=2B_a(N/2)+\sum_{j=1}^{a-1}B_j(N/2)B_{a-j}(N/2).
\]
After division by \(N^{a/2}\), the coefficient of the recursive term is \(2^{1-a/2}\). The recursion needs \(B_2\) even when the original box has more than two positions. Here \(B_2(N)=N\log N/(2\log 2)\). For \(a>2\) the coefficient is less than one. Induction using \(\lfloor j/2\rfloor+\lfloor(a-j)/2\rfloor\le\lfloor a/2\rfloor\) yields
\begin{equation}\label{eq:boxes}
 B_a(N)\ll_a N^{a/2}(1+\log N)^{\lfloor a/2\rfloor}.
\end{equation}

For each adjacent pair \(I_i,I_{i+1}\) in the box, cut the gap at \(c=\max I_i\). Then \(x\le c<y\) throughout \(I_i\times I_{i+1}\). Split the product over \((x,y)\) at \(c\). Given the phase, the products over \((x,c]\) and \((c,y)\) each depend on one coordinate. Both have supremum at most one and total variation at most three. Indeed, writing \(\rho=tp_y(\theta)\in[0,1]\), we have
\[
 \begin{aligned}
 |U_\nu(y)|&=|(1-\rho)+\rho w_\nu|\le 1-\rho+\rho|w_\nu|=1-\rho/2,\\
 |1-U_\nu(y)|&=\rho|1-w_\nu|\le 3\rho/2\le3(1-|U_\nu(y)|).
 \end{aligned}
\]
Appending a factor \(U\) to a partial product \(P\) changes it by at most \(3(|P|-|PU|)\), and these differences telescope. Reversing the direction of traversal preserves variation. Each coordinate has at most two such weights, so their product has variation at most six.

For each phase the sum over a box now factors into one-dimensional sums. Partial summation bounds each by \((1+6) M_{I_i}(f_i)\), using the endpoint value and the variation. The bound is pointwise in the phase, so the weights need not be independent of the marks. Apply H\"older's inequality with \(a/k\le1\) and sum over boxes using~\eqref{eq:boxes} to obtain
\[
 |T_s^{(d)}(\theta)|\ll_{q,r}\frac{Lt^a}{H}\,H^{a/2}
 b^{\lfloor a/2\rfloor+a\gamma_k/k}.
\]
Substitution of \(H\asymp Lb\) and \(t\asymp b/L\) proves~\eqref{eq:balance}.
\end{proof}

For four positions the exponent of \(b\) is \(6-1+2+7=14\). For five or more positions, with \(r\) fixed, the extra power of \(L^{-1/2}\) absorbs all logarithmic factors. For three positions~\eqref{eq:balance} gives \(O_{q,r}(L^{-3/2}b^{39/4})\). This already suffices for Corollary~\ref{co:A}, by using \(T_2(1)-T_2(0)=\int_0^1 T_2'(\theta)\dint\theta\) and estimating \(T_s(1)\) directly for \(s\ge3\). The stronger conclusion of Theorem~\ref{th:pair} requires a sharper estimate for \(T'_2(0)\) and \(T_3(0)\).

\begin{remark}[A fourth-moment variant]\label{rem:four}
For the cycle theorem one may avoid moments of order greater than four, even for long patterns. Only \(s>4\) needs consideration. Given the phase and a fourth marked site \(x\), let \(Z_j(x)\) be the \(j\)-th retained site of \((x,2H]\). Let \(G_n(x)\) be the conditional expectation over future retentions of
\[
 \prod_{\nu=5}^s F_{a_{i_\nu}}\big(n+Z_{i_\nu-i_4}(x)\bmod q\big),
\]
with value zero if the last required site is absent. Then \(|G_n(x)|\le C_{q,r}\). Coupling the future retentions for \(x\) and \(x+1\) gives
\[
 |G_n(x+1)-G_n(x)|\le 2C_{q,r}\,tI_{x+1},
\]
since the lists coincide unless \(x+1\) is retained. The required coefficient now comes from the four-mark sum at \(\theta=1\) with the extra weight \(G_n(x_4)\) and only the first three gap variables.

In a box, let \(c\) be the last cut, \(W(x)=\prod_{c<y<x}U_3(y)\), and \(a_x=|W(x)|\). We have \(a_x-a_{x+1}\ge a_x t I_x/2\). Summing over consecutive indices of the fourth interval gives
\[
 \sum_x a_x tI_{x+1}\le\sum_x a_{x+1}tI_{x+1}
       +\sum_x(a_x-a_{x+1})\le 2\sum_x(a_{x+1}-a_{x+2})+1\le3.
\]
Thus \(WG_n\) has bounded variation in terms of \(q,r\). The proof of Lemma~\ref{le:boxes} applies with four partial sums in \(L^4\). We retain the general moment bound for the transfer to primes.
\end{remark}

\section{An ordered three-point correlation}\label{sec:triple}

\begin{lemma}[Two weighted gaps]\label{le:triple}
Let each of \(f_1,f_2,f_3\) be \(J\) or one of the \(A_a\), and put \(R_\nu=1+(w_\nu-1)/L\), \(|w_\nu|=1/2\), for \(\nu=1,2\). Then
\begin{equation}\label{eq:triple}
 \left|\sum_{h,k\ge1} R_1^{h-1}R_2^{k-1}
 \E[f_1(0)f_2(h)f_3(h+k)]\right|
 \ll_q b^{10}(1+\log b)^3 .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The two geometric sums.}
For each fixed sufficiently large \(L\) the double series is absolutely convergent, since \(|R_\nu|\le 1-1/(2L)\) and the fields are bounded. Put
\[
  W_R(\beta)=\sum_{d\ge1} R^{d-1}e(d\beta)
      =\frac{e(\beta)}{1-R e(\beta)}.
\]
We may interchange the finite Fourier expansion and the absolutely convergent gap sums. With the convention of Lemma~\ref{le:mom}, the sum inside the absolute value in~\eqref{eq:triple} equals
\[
 \sum_{\substack{\beta_i\in(qB)^{-1}\Z/\Z,\ \beta_i\ne0\\
                  \beta_1+\beta_2+\beta_3=0\bmod1}}
       \widehat f_1(\beta_1)\widehat f_2(\beta_2)\widehat f_3(\beta_3)
       W_{R_1}(-\beta_1) W_{R_2}(\beta_3).
\]
Indeed the phase after averaging over \(n\) is \((\beta_2+\beta_3)h+\beta_3k\). For \(\|\beta\|\) the distance to the nearest integer, uniformly on both circles,
\[
 |W_{R_\nu}(\beta)|\ll\min(L,\|\beta\|^{-1}) .
\]
The bound \(2L\) follows from \(|R_\nu|\le1-1/(2L)\). For \(\|\beta\|\ge2/L\),
\[
 |1-R_\nu e(\beta)|\ge |1-e(\beta)|-|1-R_\nu|
 \ge 4\|\beta\|-3/(2L)\ge 3\|\beta\| .
\]

\emph{Large denominators.}
Write \(d_i=d'_ic_i\) as in Lemma~\ref{le:mom} and set \(D=\lcm(d_1,d_2,d_3)\), \(\sigma=1/\log z\), \(T=\exp(10\log z\log L)\). For \(D>T\), use \((D/T)^\sigma\) as a majorant and \(|\widehat f_i(\beta_i)|\le1/c_i\) from~\eqref{eq:coeff}. The contribution is
\[
 \ll q^{2+\sigma}L^2 T^{-\sigma}
 \prod_{\ell\mid B}\big(1+3(\ell-1)\ell^{\sigma-2}
                +(\ell-1)(\ell-2)\ell^{\sigma-3}\big)
 \ll q^3 L^{-8}b^{4\ee}.
\]
After bounding both geometric sums by \(2L\), we allow zero frequencies with denominator one. There are \(q^2\) triples with \(\sum_i\eta_i=0\bmod q\), each with \(\prod_i|C_{f_i}(\eta_i)|\le1\), and \(\lcm(d'_1,d'_2,d'_3)^\sigma\le q^\sigma\). At \(\ell\mid B\) the local zero-sum equation gives \(3(\ell-1)\) choices with two nonzero components and \((\ell-1)(\ell-2)\) with three. With \(j=2,3\) active components the weight is \(\ell^{\sigma-j}\), and with none it is one. Now \(T^{-\sigma}=L^{-10}\) and \(\ell^\sigma\le\ee\), so Mertens' theorem gives the bound.

\emph{The common divisor.}
For \(D\le T\) we have \(c_i\le d_i\le T\), so uniformly
\[
 \frac{c_i}{\ph(c_i)}\ll 1+\log\log T\ll 1+\log b.
\]
Indeed, primes up to \(\log T\) cost \(O(\log\log T)\) by Mertens' theorem. The remaining primes dividing \(c_i\) number at most \(\log T/\log\log T\) and contribute \(O(1/\log T)\) each to the logarithm of the product. Using \(|C_{f_i}|\le2\delta\), \(d'_i\le q\) and \(\delta v=\alpha\) in~\eqref{eq:coeff}, we extract \(O(q^3\alpha^3(1+\log b)^3)\), leaving the weights \(1/d_i\).

Represent the two endpoint frequencies in \((-1/2,1/2]\) by reduced fractions
\[
 \beta_1=\frac{a}{gx},\qquad \beta_3=\frac{a'}{gy},
 \qquad g=(d_1,d_3),\quad (x,y)=1,\quad c=ay+a'x .
\]
We have \((c,x)=(ay,x)=1\) and \((c,y)=(a'x,y)=1\), hence \((c,xy)=1\). The middle frequency \(\beta_2=-c/(gxy)\bmod1\) has denominator dividing \(\lcm(d_1,d_3)=gxy\). Since \(\beta_2\ne0\),
\begin{equation}\label{eq:den}
 D=gxy,\qquad gxy\nmid c,\qquad d_2=\frac{gxy}{(c,g)} .
\end{equation}
In particular \((c,gxy)=(c,g)\) even when \(g\) and \(xy\) share a prime. Since \(\|\beta_1\|=|a|/(gx)\) and \(\|\beta_3\|=|a'|/(gy)\), the two geometric sums together with the three remaining denominator weights satisfy
\[
 \frac{|W_{R_1}(-\beta_1)W_{R_2}(\beta_3)|}{d_1d_2d_3}
       \ll \frac{(c,g)}{gxy|aa'|}.
\]
On the original range we have \(c\ne0\) and
\[
  u=|a|y\le D/2,\qquad v_1=|a'|x\le D/2,\qquad
  uv_1=xy|aa'| .
\]

For fixed \(a,a',x,y\), the integers \(c,u,v_1\) are independent of \(g\). For each admissible \(g\), the two endpoints determine \(\beta_2\) uniquely modulo one, so each tuple \((a,a',x,y,g)\) accounts for at most one ordered frequency triple. We now extend only the nonnegative majorant \((c,g)/(g u v_1)\) to all \(g\mid qB\), keeping \(u,v_1\le T/2\) and relaxing \(gxy\nmid c\) to \(c\ne0\). The added terms need not represent reduced fractions or admissible triples. The identity \((c,g)=\sum_{d\mid(c,g)}\ph(d)\) gives
\[
 \sum_{g\mid qB}\frac{(c,g)}g
 =\sum_{d\mid (|c|,qB)}\frac{\ph(d)}d\sum_{j\mid qB/d}\frac1j
 \le \tau(|c|)\prod_{\ell\mid qB}(1-1/\ell)^{-1}
 =\frac{\tau(|c|)}{\alpha},
\]
where \(\tau\) denotes the divisor function. The inner divisor sum was bounded by a product of infinite geometric series, which also covers prime powers in \(q\).

\emph{The remaining divisor sum.}
Put \(M=\lfloor T\rfloor\). The signs of \(a,a'\) cost a factor of at most four. For each choice, \(c=\pm u\pm v_1\), and factoring \(u=|a|y\) and \(v_1=|a'|x\) gives at most \(\tau(u)\tau(v_1)\) possibilities. It suffices to bound, for either sign,
\[
 \sum_{\substack{u,v_1\le M\\v_1\pm u\ne0}}
       \frac{\tau(u)\tau(v_1)\tau(|v_1\pm u|)}{uv_1}.
\]
By symmetry take \(u\le v_1\) and put \(w=v_1\pm u>0\). For fixed \(u\), \(v_1\mapsto w\) is injective and \(w\le2v_1\) gives \(1/v_1\le2/w\) even near cancellation. Cauchy--Schwarz gives
\[
 \sum_{\substack{u\le v_1\le M\\w>0}}\frac{\tau(v_1)\tau(w)}{v_1}
 \le\left(\sum_{v_1\le M}\frac{\tau(v_1)^2}{v_1}\right)^{1/2}
 \left(2\sum_{w\le2M}\frac{\tau(w)^2}{w}\right)^{1/2}
 \ll (1+\log M)^4 .
\]
Here \(\tau(n)^2\le d_4(n)\), since \((j+1)^2\le\binom{j+3}3\) on prime powers, and counting ordered factorizations gives
\(\sum_{n\le M}d_k(n)/n\le(1+\log M)^k\).
The remaining sum of \(\tau(u)/u\) costs two further powers. Restoring the factors set aside, the contribution for \(D\le T\) is
\[
 \ll q^3\alpha^2(1+\log b)^3(1+\log T)^6
 \ll q^3 b^{10}(1+\log b)^3 .
\]
For \(D\le T\) we used only \(|W_R(\beta)|\ll\|\beta\|^{-1}\). Since \(\log T=200b^2\), the divisor sum costs \(b^{12}\), reduced to \(b^{10}\) by \(\alpha^2\asymp b^{-2}\).
\end{proof}

Compare the counts in~\cite[Theorem~4 and Section~2.2]{BK} and~\cite[Lemma~B.4]{FreiB}. Here the order fixes the two weighted frequencies, and~\eqref{eq:den} allows prime powers in \(q\).

\subsection{The surviving terms}
In \(T'_2(0)\) the inserted site lies strictly between the two marks. If the gaps on either side are \(h,k\), the \(h-1\) and \(k-1\) remaining interior factors both have ratio \(R\). In \(T_3(0)\) the two ratios can differ. By stationarity, extending the two gaps to infinity gives
\begin{align*}
 T'_2(0)&=Lt^3(w-1)\sum_{h,k\ge1}R^{h-1}R^{k-1}
       \E[A_1^*(0)J_h A_2^*(h+k)]+O_q(L^{-10}),\\
 &\hspace{35mm}R=1+(w-1)/L .
\end{align*}
For \(T_3(0)\) replace \(J_h\) by the middle mark \(A_2^*(h)\), use \(A_3^*\) at the right endpoint, allow two different ratios and omit \(w-1\). The average over \(x_1\) disappears by translation invariance. Every added term has \(h+k>H\), and the unnormalized tail is
\(\ll_q\sum_{d>H} d\exp(-(d-2)/(2L))\ll_q L(H+L)\exp(-H/(2L))\ll_q L^{-10}\).
Lemma~\ref{le:triple} gives, for both terms,
\[
 O_q\big(Lt^3 b^{10}(1+\log b)^3\big)
 =O_q\big(L^{-2}b^{13}(1+\log b)^3\big)=O_q(L^{-2}b^{14}).
\]
Since \(t=1/(L\alpha)\) and \(\alpha\asymp b^{-1}\), the prefactor costs three powers of \(b\). The last step uses \((1+\log b)^3=o(b)\). Together with Lemma~\ref{le:boxes} and~\eqref{eq:t2}--\eqref{eq:t3}, this leaves only \(T_2(0)\) for each pair of indices.

\section{Pair kernels and the LOS coefficients}\label{sec:kernels}

For two marks with \(j\) retained sites strictly between them, extracting \(w^j\) from \((1-1/L+w/L)^{h-1}\) gives the weight
\[
 p_j(h;L)=\binom{h-1}{j}L^{-j}\vartheta_L^{h-1-j},
 \qquad \vartheta_L=1-1/L,
\]
taken to be zero for \(h\le j\). Let \(\widehat K_j\) denote~\eqref{eq:K} with \(p_j(h;L)\) in place of \(g_j(h/L)\).

Fix \(1\le h\le2H\) and condition on \(n+x_1\equiv c\bmod q\). Since \((q,B)=1\), the residues of \(n+x_1\) modulo the primes dividing \(B\) remain independent and uniform. The probability that both endpoints pass the sieve up to \(z\) is \(v^2 S_q^{(z)}(h)\) if \(c,c+h\in\U\) and zero otherwise. As \(h<z\), the omitted factors have product \(1+O(1/z)\). Local zeros agree. We have
\[
 S_q(h)\le\prod_{\ell\mid h}\frac{\ell}{\ell-1}\le h,\qquad
 p_j(h;L)\ll_j(1+h/L)^j\exp(-h/L).
\]
Thus completing the product costs \(O_{q,j}(L/z)\) after normalization. The finite window weights the gap \(h<2H\) by \(\min(H,2H-h)/H\). Replacing this by one and extending to all \(h\) costs \(O_{q,j}(L^{-10})\), since only \(h>H\) are affected. Averaging over \(c\bmod q\) now gives
\begin{align}
 [w^j]T_2(0)&=\frac{Lt^2v^2}q\sum_{c,d\in\U}
   F_a(c)F_{a'}(d)\widehat K_j(d-c;L)+O_{q,j}(L^{-10})\notag\\
 &=\frac qL(\pr\widehat K_j)_{a,a'}+O_{q,j}(L^{-10}),\label{eq:pairs}
\end{align}
because \(Lt^2v^2/q=q/(m^2L)\).

\subsection{An elementary change of weights}
\begin{lemma}\label{le:weight}
For fixed \(q,j\), entrywise,
\[
 \pr\widehat K_j(\cdot;L)=\pr K_j(\cdot;L)+O_{q,j}(b/L).
\]
\end{lemma}
\begin{proof}
We first show, uniformly in \(u\bmod q\), that
\begin{equation}\label{eq:mean}
 \sum_{\substack{1\le h\le x\\h\equiv u\bmod q}}S_q(h)
       =\frac{x}{q}+O_q(\log(2+x))\qquad (x\ge0).
\end{equation}
Let \(\lambda=2\) if \(q\) is odd and \(\lambda=1\) otherwise. Write
\[
 C=\prod_{\ell\nmid 2q}\left(1-\frac1{(\ell-1)^2}\right),\qquad
 a(d)=\ind_{(d,2q)=1}\mu^2(d)\prod_{\substack{\ell\mid d\\\ell>2}}\frac1{\ell-2}.
\]
The local factors give \(S_q(h)=\lambda C\ind_{\lambda\mid h}\sum_{d\mid h}a(d)\) and \(C\sum_d a(d)/d=1\). If \(a(d)\ne0\), the number of \(1\le h\le x\) in the progression with \(\lambda d\mid h\) is \(x/(q\lambda d)+O(1)\). Also
\(\sum_{d\le x}a(d)\ll\log(2+x)\), since
\(\prod_{3\le\ell\le x}(1+1/(\ell-2))\ll V(x)^{-1}\)
by comparison of local factors. Summing over dyadic blocks gives
\(\sum_{d>x}a(d)/d\ll \log(2+x)/x\) for \(x\ge1\). This proves~\eqref{eq:mean}.

Partial summation against \(g_j(h/L)\), using \(\int_0^\infty g_j(y)\dint y=1\) and
\(\int_0^\infty |g'_j(y)|\log(2+y)\dint y<\infty\), gives \(K_j(u;L)=L/q+O_{q,j}(b)\). In particular \(\pr K_j=O_{q,j}(b)\), since the projection annihilates constants. Since \(S_q(h)\le h\), exponential decay gives locally uniform convergence of the series and its first two derivatives for \(L>0\). Termwise differentiation gives
\begin{equation}\label{eq:derivK}
 L\,\partial_L K_j(u;L)=(j+1)K_{j+1}(u;L)-jK_j(u;L).
\end{equation}
After projection the derivative is \(O_{q,j}(b/L)\).

Set \(U=-1/\log\vartheta_L=L-1/2+O(L^{-1})\), and define \(c_{j,i}\) by
\(\prod_{\nu=1}^j(h-\nu)=\sum_{i=0}^j c_{j,i}h^i\), with empty product one. Since \(\vartheta_L^h=\exp(-h/U)\), we have the exact identity
\begin{equation}\label{eq:cambio}
 \widehat K_j(u;L)=\frac{\vartheta_L^{-1-j}}{j!\,L^j}
              \sum_{i=0}^j c_{j,i}\,i!\, U^i K_i(u;U).
\end{equation}
The polynomial vanishes for \(1\le h\le j\). Write \(G_i(L)=\pr K_i(\cdot;L)\), with \(G_{-1}=0\). The projected kernels are \(O_{q,i}(b)\). By~\eqref{eq:derivK} their first and second derivatives are \(O_{q,i}(b/L)\) and \(O_{q,i}(b/L^2)\), respectively. In~\eqref{eq:cambio} the coefficient of \(G_j(U)\) is
\(\vartheta_L^{-1-j}(U/L)^j=1+(1+j/2)/L+O_j(L^{-2})\).
For \(j\ge1\), \(c_{j,j-1}=-j(j+1)/2\), so the coefficient of \(G_{j-1}(U)\) is \(-(j+1)/(2L)+O_j(L^{-2})\). All lower coefficients are \(O_j(L^{-2})\).

Taylor's formula gives \(G_j(U)=G_j(L)-G_j'(L)/2+O_{q,j}(b/L^2)\). Substituting~\eqref{eq:derivK} and evaluating the remaining terms at \(L\), we obtain
\[
 \pr(\widehat K_j-K_j)
 =\frac{j+1}{2L}\big(2G_j-G_{j-1}-G_{j+1}\big)+O_{q,j}(b/L^2),
\]
where all kernels are now evaluated at \(L\). This proves the claimed \(O_{q,j}(b/L)\) estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pair}]
Sum~\eqref{eq:pairs} over the pairs in~\eqref{eq:mark}. Lemma~\ref{le:weight} costs \(O_{q,r}(L^{-2}b)\), and the window contributes \(O_{q,r}(L^{-2}b^{10})\). Sections~\ref{sec:interp} and~\ref{sec:triple} bound the remaining terms by \(O_{q,r}(L^{-2}b^{14})\). There are at most \(2^r\) subsets of marks. Dividing by \(m^r\) proves~\eqref{eq:C}. The proof for the local and thinned models of Lemma~\ref{le:coupling} uses only the mean spacing \(L\) and the stated window bounds. Thus~\eqref{eq:C} holds in those models for every sufficiently large real \(L\), conditional on retention at the starting site, uniformly in the allowed \(W\).
\end{proof}

\subsection{Evaluation of the pair kernels}\label{sec:mellin}
\begin{lemma}[Asymptotics of the pair kernels]\label{le:mellin}
For fixed \(q,j\), \(0<\eps<1/2\), and uniformly in \(u\bmod q\),
\begin{align}
 K_0(u;L)&=\frac Lq-\frac\delta2\ind_{u=0}\log L+C_q(u)
                +O_{q,\eps}(L^{-1/2+\eps}),\label{eq:kzero}\\
 K_j(u;L)&=\frac Lq-\frac{\delta}{2j}\ind_{u=0}
                +O_{q,j,\eps}(L^{-1/2+\eps})\qquad(j\ge1).\label{eq:kplus}
\end{align}
In particular,
\begin{equation}\label{eq:c0}
 C_q(0)=\frac{\delta}{2}
 \left(\log\frac{q}{2\pi}-\sum_{\ell\mid q}\frac{\log\ell}{\ell-1}\right).
\end{equation}
Write \(C_q^+(u)=(C_q(u)+C_q(-u))/2\) for every \(u\bmod q\). For \(u\ne0\bmod q\), put \(Q=q/(q,u)\). With \(\Lambda\) the von Mangoldt function,
\[
 C_q^+(u)
     =-\frac{\delta}{2}\frac{\Lambda(Q)}{\ph(Q)} .
\]
\end{lemma}
\begin{proof}
We follow the pair series calculation in~\cite[Sections~2--3]{LOS}. Put \(d=(u,q)\), \(Q=q/d\), and \(u_0=u/d\bmod Q\). For \(u=0\) we use the trivial character modulo one. Since \(S_q(dn)=S_q(n)\), character orthogonality for \(\re s>1\) gives
\begin{align*}
 \mathcal D_u(s)&=\sum_{\substack{h\ge1\\h\equiv u\bmod q}} S_q(h)h^{-s}\\
 &=\frac{d^{-s}}{\ph(Q)}\sum_{\chi\bmod Q}\overline{\chi(u_0)}
       L(s,\chi)L(s+1,\chi)A_{q,\chi}(s),\\
 A_{q,\chi}(s)&=\prod_{\ell\mid q}(1-\chi(\ell)\ell^{-1-s})
  \prod_{\ell\nmid q}\left(1-\frac{(1-\chi(\ell)\ell^{-s})^2}{(\ell-1)^2}\right).
\end{align*}
The kernel in~\eqref{eq:proj} uses the column label minus the row label. For \(h=dn\), the congruence \(h\equiv u\bmod q\) is equivalent to \(n\equiv u_0\bmod Q\). Its indicator is
\(\ph(Q)^{-1}\sum_{\chi\bmod Q}\chi(n)\overline{\chi(u_0)}\). For \(Q>1\), dropping the conjugation would select \(u_0^{-1}\bmod Q\).
Here \(L(s,\chi)\) denotes a Dirichlet \(L\)-function. For \(\ell\nmid q\), put \(w=\chi(\ell)\ell^{-s}\). The local Dirichlet series is
\(1-(\ell-1)^{-2}+\ell w/((\ell-1)(1-w))\),
which gives the stated factorization even for \(\ell=2\). The product for \(A_{q,\chi}\) converges absolutely for \(\re s>-1/2\).

Mellin inversion gives the integrand \(\Gamma(s+j)\mathcal D_u(s)L^s/j!\) on \(\re s=2\). Shift to \(\re s=-1/2+\eps\). The exponential decay of the gamma factor dominates the polynomial growth of the Dirichlet \(L\)-functions in this strip. For the principal character \(\chi_0\bmod Q\), every prime \(p\nmid Q\) contributes \(1-p^{-2}\) to \(A_{q,\chi_0}(1)\), even if \(p\mid q\). Thus \(L(2,\chi_0)A_{q,\chi_0}(1)=1\). Since \(L(s,\chi_0)\) has residue \(\ph(Q)/Q\) at \(s=1\), the residue of \(\mathcal D_u\) there is \(1/(dQ)=1/q\). At zero, for \(Q>1\), the product \(\prod_{\ell\mid Q}(1-\ell^{-s})\) in \(L(s,\chi_0)\) cancels the pole of \(L(s+1,\chi_0)\). Thus \(C_q(u)=\mathcal D_u(0)\) in this case.

In \(C_q^+(u)\) the odd characters cancel, and each even nonprincipal character has \(L(0,\chi)=0\). The principal character contributes zero if two distinct primes divide \(Q\). For \(Q=\ell^k\), \(k\ge1\), the single factor \(1-\ell^{-s}\) has derivative \(\log\ell\) at zero. The residue of \(L(s+1,\chi_0)\) times \(A_{q,\chi_0}(0)\) is
\((1-1/\ell)\prod_{p\mid q,\,p\ne\ell}(1-1/p)=\delta\).
Multiplication by \(\zeta(0)/\ph(Q)\) and the derivative gives the asserted formula, in agreement with LOS~\cite[Proposition~2.1]{LOS}.

For \(Q=1\), the function \(\mathcal D_0(s)=q^{-s}\zeta(s)\zeta(s+1)A_{q,1}(s)\) has residue \(-\delta/2\) at zero. We use
\[
 A_{q,1}(0)=\delta,\qquad
 \frac{A'_{q,1}(0)}{A_{q,1}(0)}
   =\sum_{\ell\mid q}\frac{\log\ell}{\ell-1},\qquad
 \Gamma(s)\zeta(1+s)=s^{-2}+O(1).
\]
Together with \(\zeta(0)=-1/2\) and \(\zeta'(0)=-\tfrac12\log(2\pi)\), this gives a residue of \(-(\delta/2)\log L+C_q(0)\) for \(j=0\), with~\eqref{eq:c0}. For \(j\ge1\) use \(\Gamma(j)/j!=1/j\).
\end{proof}

\begin{remark}[Size of the weight correction]
Put \(J^*_{a,a'}=\ind_{a=a'}-1/m\). In the last display of the proof of Lemma~\ref{le:weight}, only \(G_0\) has a logarithmic term, namely \(-(\delta/2)J^*\log L\). Hence the bound in that lemma is sharp for \(j=0,1\), with opposite leading terms \(-\delta J^*(\log L)/(2L)\) and \(+\delta J^*(\log L)/(2L)\), respectively. For \(j\ge2\), substituting~\eqref{eq:kplus} gives
\[
 \pr(\widehat K_j-K_j)=\frac{\delta J^*}{2j(j-1)L}
       +O_{q,j,\eps}(L^{-3/2+\eps}).
\]
These estimates concern only the change of weights. The error in Theorem~\ref{th:pair} also includes the terms with three or more centered positions.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{co:A}]
Projection sends \(\ind_{a=a'}\) to \(\ind_{a=a'}-1/m\). The logarithmic term of \(q\pr K_0\) therefore contributes \(D(a,a')\log L\), while the constant term of \(q\pr K_j\), \(j\ge1\), contributes \(D(a,a')/j\). Theorem~\ref{th:pair} now gives~\eqref{eq:A}.

For the comparison with LOS let \(h\in\{1,\ldots,q\}\) represent \(a'-a\), and set \(\beta_q(v)=1/2-v/q\) on the same representatives. In particular \(\beta_q(0)=-1/2\). The geometric sum on the progression \(v\) is \(L/q+\beta_q(v)+O_q(L^{-1})\). Thus the constant in LOS~\cite[Proposition~2.1]{LOS} is \(S_0^c(q,v)=C_q(v)-\beta_q(v)\), also for \(v=0\).

For \(c\in\U\), the positive representatives of \(c-a,a'-c\) sum to \(h\) on the open arc from \(a\) to \(a'\), and to \(h+q\) elsewhere. Hence, in the notation of~\cite[(2.7)]{LOS},
\[
 \sum_{c\in\U}\big(\beta_q(c-a)+\beta_q(a'-c)\big)
 =\#\{0<t<h:a+t\in\U\}-\delta h=:\eps_q(a,a').
\]
The grand mean of \(\beta_q\) is \(-1/(2m)\) by cancellation off the diagonal. Consequently
\[
 (\pr C_q)_{a,a'}=(\pr S_0^c(q,\cdot))_{a,a'}
   +\beta_q(h)-\frac{\eps_q(a,a')}{m}-\frac1{2m}.
\]
On the diagonal \(h=q\), the open arc contains \(m-1\) units, so \(\eps_q(a,a)=-1\) and the geometric contribution is \(-1/2+1/(2m)\). In the row sum \(v=c-a\) gives \((v+a,q)=1\), and in the column sum \(v=a'-c\) gives \((v-a',q)=1\). The grand mean uses \(v=d-c\). This is exactly \(c_2(q;(a,a'))/q\) in~\cite[(2.21)]{LOS}, with the ordered difference \(a'-a\). For the nonadjacent pairs, replacing the lag \(j\) in Corollary~\ref{co:A} by \(j+1\) gives the sum in the LOS main conjecture.
\end{proof}

\section{Divisors of the predecessors of successive survivors}\label{sec:cov}

Suppose \(q\) is squarefree. By the Chinese remainder theorem a uniform element of \(\U\) is a vector of independent coordinates. Let \(P_\ell F\) denote averaging \(F\) over the coordinate modulo \(\ell\) alone. All norms and inner products on \(\U\) use uniform probability measure.

\begin{corollary}[Covariance at successive survivors]\label{co:cov}
For a real function \(F\) of mean zero on \(\U\) and every \(\eps>0\),
\begin{equation}\label{eq:cov}
 \Cov(F(Y_1),F(Y_2))=
 \frac{\sum_{\ell\mid q}\log\ell\,\|F-P_\ell F\|_2^2
  -\log(2\pi L)\|F\|_2^2}{2L}+O_{q,F,\eps}(L^{-3/2+\eps}).
\end{equation}
In particular, writing \(\omega_q(n)=\sum_{\ell\mid q}\ind_{\ell\mid n}\), we have
\begin{equation}\label{eq:omega}
 \Cov\big(\omega_q(Y_1-1),\omega_q(Y_2-1)\big)
 =-\frac{1}{2L}\sum_{\ell\mid q}\frac{\ell-2}{(\ell-1)^2}
       \log\frac{2\pi L}{\ell}+O_{q,\eps}(L^{-3/2+\eps}).
\end{equation}
\end{corollary}
\begin{proof}
Sum~\eqref{eq:A} for \(r=2\) with weights \(F(a)F(a')\). Centering removes the row and column means. Only the symmetric part of \(C_q(u)\) contributes. Since \(q\) is squarefree, Lemma~\ref{le:mellin} gives \(C_q^+(u)=0\) off the diagonal unless \(Q=\ell\) is prime, in which case \(C_q^+(u)=-\delta\log\ell/(2(\ell-1))\).

For each \(a\), summing \(F(a')\) over the classes differing from \(a\) exactly in the coordinate at \(\ell\) gives \((\ell-1)P_\ell F(a)-F(a)\). By~\eqref{eq:c0} the constant contribution, multiplied by \(2L\), becomes
\[
 \log\frac q{2\pi}\|F\|_2^2
       -\sum_{\ell\mid q}\log\ell\,\langle F,P_\ell F\rangle .
\]
Use \(\langle F,P_\ell F\rangle=\|P_\ell F\|_2^2\), the identity \(\log q=\sum_{\ell\mid q}\log\ell\), and the logarithmic term of~\eqref{eq:A} to obtain~\eqref{eq:cov}.

Take \(F(a)=\omega_q(a-1)-\sum_{\ell\mid q}1/(\ell-1)\). Its prime components are orthogonal by independence. Each has variance \((\ell-2)/(\ell-1)^2\), which is also \(\|F-P_\ell F\|_2^2\). This proves~\eqref{eq:omega}.
\end{proof}

Equation~\eqref{eq:cov} expresses the symmetric coefficients of~\cite[(1.1)--(1.2)]{LOS} as a quadratic form. For any fixed set of prime divisors of \(q\) containing an odd prime, the covariance in~\eqref{eq:omega} is eventually negative. Removing the cutoff on the prime divisors would require estimates uniform in \(q\).

\begin{remark}[Arbitrary fixed moduli]
The same symmetric coefficients have a simple expression in terms of character conductors. Let \(q\ge3\) be arbitrary, \(F\) real and of mean zero on \(\U\), and
\(\widehat F(\chi)=m^{-1}\sum_{a\in\U}F(a)\overline{\chi(a)}\).
If \(f_\chi\) denotes the conductor of \(\chi\bmod q\), then
\[
 \Cov(F(Y_1),F(Y_2))=
 -\frac1{2L}\sum_{\chi\ne\chi_0}|\widehat F(\chi)|^2
       \log\frac{2\pi L}{f_\chi}
 +O_{q,F,\eps}(L^{-3/2+\eps}).
\]

Indeed, fix \(\ell^e\Vert q\). For \(0\le k\le e\) let \(P_{\ell,k}\) average over the classes in \(\U\) congruent to \(a\bmod q/\ell^k\), so \(P_{\ell,0}=I\). Each such set has size \(n_k=\ell^k\) for \(k<e\), and \(n_e=\ph(\ell^e)\). For \(1\le k\le e\), the classes with \(q/(q,a'-a)=\ell^k\) form the difference of the sets for \(k\) and \(k-1\). Their contribution is evaluated by telescoping
\[
 \sum_{k=1}^e\frac{n_kP_{\ell,k}-n_{k-1}P_{\ell,k-1}}{\ph(\ell^k)}
   =\sum_{k=1}^e P_{\ell,k}-\frac{I}{\ell-1}.
\]
By Lemma~\ref{le:mellin} the left side enters the quadratic form for \(2L\) times the covariance with factor \(-\log\ell\). Its identity term cancels the corresponding term of~\eqref{eq:c0}. The term \(\log q\) in~\eqref{eq:c0} supplies \(e\log\ell\) for this prime. Thus the coefficient of \(\log\ell\) is the quadratic form of \(\sum_{k=1}^e(I-P_{\ell,k})\). Averaging a character over a coset of the reduction kernel preserves it if \(f_\chi\mid q/\ell^k\) and gives zero otherwise. The last operator therefore acts on \(\chi\) by \(v_\ell(f_\chi)\). Summing over \(\ell\) and using Parseval's identity gives the formula. For instance, for \(q=8\) a nonprincipal character induced from modulus four has conductor four, whereas a primitive character has conductor eight.
\end{remark}

\section{Repetitions and the Riemann hypothesis}\label{sec:cinco}

\subsection{Summing the diagonal}
Let \(A_q(h)\) count the classes \(c\bmod q\) for which \(c,c+h\in\U\). For \(d\ge1\) and \(u>0\), put
\[
 U_d(u)=\sum_{h\ge1} S_d(h)\ee^{-h/u},\qquad
 T_q^{=}(u)=\frac1m+\frac{qU_q(u/q)-U_1(u)}{mu}.
\]
In particular \(S_1\) includes all local factors. We first obtain the unconditional identities
\begin{equation}\label{eq:trace}
 \sum_{a\in\U}\mathcal T_L((a,a))=T_q^{=}(L),\qquad
 D_q(Z)=T_q^{=}(L)+O_q(L^{-2}b^{14}).
\end{equation}
Indeed, \(\sum_{a\in\U} F_a(c)F_a(d)=m^2\ind_{c=d}-m\). Summing~\eqref{eq:proj} on the diagonal, the correction to \(1/m\) in~\eqref{eq:C} becomes
\[
 \frac{q}{m^2L}\sum_{h\ge1}
 \left(m\ind_{q\mid h}-\frac{A_q(h)}m\right)S_q(h)\ee^{-h/L}.
\]
For \(\ell^e\Vert q\), there are \(\ell-\nu_\ell(\{0,h\})\) admissible residues modulo \(\ell\), each with \(\ell^{e-1}\) lifts. The Chinese remainder theorem and the local factors of \(S_1\) give
\begin{equation}\label{eq:aq}
 A_q(h)=q\prod_{\ell\mid q}\left(1-\frac{\nu_\ell(\{0,h\})}{\ell}\right),
 \qquad A_q(h)S_q(h)=\frac{m^2}q S_1(h).
\end{equation}
The argument uses multiplication throughout, so it remains valid at a vanishing local factor. The first term contributes \(qU_q(L/q)/(mL)\), since \(S_q(qh)=S_q(h)\). The second contributes \(-U_1(L)/(mL)\), proving~\eqref{eq:trace}. Both sums are now unrestricted in \(h\). Their Mellin transforms involve only \(\zeta\).

\subsection{Mellin transforms}
Write \(\delta_d=\ph(d)/d\) and \(\lambda_d=\sum_{\ell\mid d}\log\ell/(\ell-1)\), so that \(\delta_1=1\) and \(\lambda_1=0\). For \(\re s>1\), the unrestricted analogue of Lemma~\ref{le:mellin} gives
\begin{align}
 \int_0^\infty U_d(u)u^{-s-1}\dint u
 &=\Gamma(s)\frac{\zeta(s)\zeta(s+1)}{\zeta(2s+2)}E_d(s),\label{eq:Umellin}\\
 E_d(s)&=\prod_{\ell\mid d}\frac1{1+\ell^{-s-1}}
 \prod_{\ell\nmid d}\frac{1-(1-\ell^{-s})^2/(\ell-1)^2}
                         {1-\ell^{-2s-2}}.\label{eq:E}
\end{align}
For \(\ell\mid d\) the local Dirichlet series is \((1-\ell^{-s})^{-1}\). Extracting the two zeta factors in the numerator leaves \(1-\ell^{-s-1}\), which upon division by \(1-\ell^{-2s-2}\) gives the first product of~\eqref{eq:E}. On \(\sigma=\re s\ge-1+\kappa\), for \(\kappa>0\), the factors in the second product differ from one by
\(O_\kappa(\ell^{-2}+\ell^{-2-\sigma}+\ell^{-3-2\sigma})\).
The product therefore converges absolutely for \(\re s>-1\).

The residue in~\eqref{eq:Umellin} at one is one. The polar part at zero is
\[
 -\frac{\delta_d}{2s^2}
 -\frac{\delta_d}{2s}\big(\log(2\pi)+\lambda_d\big).
\]
This follows from the expansion used for~\eqref{eq:c0}, omitting the factor \(d^{-s}\) that would impose \(d\mid h\). After multiplication by \(u^s\), the residue at zero is \(-(\delta_d/2)(\log(2\pi u)+\lambda_d)\).

\begin{proof}[Proof of Theorem~\ref{th:rh}]
Assume RH and fix \(0<\eps<1/4\). For large \(|T|\), the disk about \(w_0=2+iT\) of radius \(R=3/2-\eps\) is free of zeros and poles of \(\zeta\). For \(Y=\lfloor |T|\rfloor\) and \(\sigma=\re w\), partial summation gives, uniformly on this disk,
\[
 \zeta(w)=\sum_{n\le Y}n^{-w}+\frac{Y^{1-w}}{w-1}
              +O\big(|w|Y^{-\sigma}/\sigma\big).
\]
Since \(\sigma\ge1/2+\eps\), this gives \(|\zeta(w)|\ll |T|^{1/2}\). Thus \(h(w)=\log|T|-\log|\zeta(w)|\) is positive and harmonic for large \(|T|\). At the center the Euler product gives \(\log|\zeta(w_0)|=O(1)\). For \(r_0=3/2-2\eps\), Harnack's inequality yields
\[
 h(w)\le\frac{R+r_0}{R-r_0}h(w_0)\ll_\eps\log |T|
 \qquad (|w-w_0|\le r_0).
\]
This covers \(1/2+2\eps\le\re w\le2\) at height \(T\). The Euler product handles \(\re w\ge2\), and the reciprocal extends through the pole at one by zero. Thus \(1/\zeta(w)\) has at most polynomial growth on \(\re w\ge1/2+2\eps\).

Shift the inversion contour in~\eqref{eq:Umellin} from \(2\) to \(\re s=-3/4+\eps\). In this strip \(w=2s+2\) has \(\re w\ge1/2+2\eps\), and \(E_d(s)\) is uniformly bounded by absolute convergence. The apparent exceptional point \(s=-1/2\) gives a zero of \(1/\zeta(2s+2)\). By Stirling's formula, at height \(t\) with \(|t|\ge1\) the integrand is
\[
 \ll_{d,\eps}u^{\re s}(1+|t|)^{A_\eps}\exp(-\pi |t|/2)
\]
for some \(A_\eps\). The horizontal integrals vanish for each \(u\), and the new vertical integral is \(O_{d,\eps}(u^{-3/4+\eps})\). Only the residues at one and zero remain. Thus
\begin{equation}\label{eq:Uexp}
 U_d(u)=u-\frac{\delta_d}{2}\big(\log(2\pi u)+\lambda_d\big)
           +O_{d,\eps}(u^{-3/4+\eps}).
\end{equation}
The linear terms cancel in \(qU_q(L/q)-U_1(L)\), leaving
\[
 -\frac{m-1}{2}\log(2\pi L)+\frac m2(\log q-\lambda_q)
          +O_{q,\eps}(L^{-3/4+\eps}).
\]
Divide by \(mL\) and apply~\eqref{eq:trace}, using \(L^{-2}b^{14}=o(L^{-7/4})\). The assertion for \(\eps\ge1/4\) follows by choosing a smaller \(\eps\).
\end{proof}

Summing over the common residue leaves only \(\zeta\) in the denominator. Section~\ref{sec:individual} treats the nonprincipal characters that can occur for individual patterns.

\subsection{The converse modulo five and the endpoint exponent}
For \(q=5\), \(A_5(h)\) is four if \(5\mid h\) and three otherwise. Using \(S_5(5h)=S_5(h)\) gives
\begin{align}
 G(u)&=5U_5(u/5)-U_5(u),\qquad T_5^{=}(u)=\frac14+\frac{15}{64u}G(u),
       \label{eq:GU}\\
 D_5(Z)&=\frac14+\frac{15}{64L}G(L)+O(L^{-2}b^{14}).\label{eq:diag}
\end{align}
Indeed \(S_1(h)=S_5(h)(15+5\ind_{5\mid h})/16\), whence \(U_1(u)=(15U_5(u)+5U_5(u/5))/16\). The Mellin transform of \(G\) for \(\re s>1\) is
\begin{equation}\label{eq:mel}
 \int_0^\infty G(u)u^{-s-1}\dint u
 =\Gamma(s)(5^{1-s}-1)
       \frac{\zeta(s)\zeta(s+1)}{\zeta(2s+2)}E_5(s).
\end{equation}
The factor \(5^{1-s}-1\) cancels the pole at one. An unconditional shift to \(\re s=-1/4\), valid also after differentiation of the inversion integral, gives
\begin{equation}\label{eq:deriv}
 G(u)=O(1+\log u),\qquad G'(u)=O(1/u)\quad (u\ge2).
\end{equation}
Define \(H_5(u)=G(u)+(8/5)\log(2\pi u/5)\), without any hypothesis on the zeros. Equation~\eqref{eq:diag} yields the unconditional comparison
\[
 D_5(Z)-B_5(L)=\frac{15}{64L} H_5(L)+O(L^{-2}b^{14}).
\]
Under RH, equation~\eqref{eq:Uexp} gives
\begin{equation}\label{eq:Gremainder}
 H_5(u)=O_\eps(u^{-3/4+\eps}).
\end{equation}

\begin{proposition}[One-sided bounds and oscillation]\label{pr:front}
Write \(\mathcal E(Z)=D_5(Z)-B_5(L)\) and fix either sign \(\xi\in\{1,-1\}\). Then RH is equivalent to the following assertion for that sign alone. For every \(\eps>0\) there is a constant \(A_\eps>0\) such that, for all sufficiently large \(Z\),
\[
 \xi\mathcal E(Z)\le A_\eps L^{-7/4+\eps}.
\]
Assume RH. Let \(\rho\) be a nontrivial zero of \(\zeta\) of multiplicity \(d\), put \(s_\rho=\rho/2-1\), and let \(\mathcal M\) denote the right side of~\eqref{eq:mel}. Then
\[
 C_\rho=\lim_{s\to s_\rho}(s-s_\rho)^d\mathcal M(s)\ne0,\qquad
 \limsup_{Z\to\infty}
   \frac{\xi L^{7/4}\mathcal E(Z)}{(\log L)^{d-1}}
 \ \ge\ \frac{15\,|C_\rho|}{64\,(d-1)!}.
\]
In particular, unconditionally, \(\mathcal E(Z)=\Omega_\pm(L^{-7/4})\). A one-sided bound of order \(L^{-7/4}\) for either sign would imply RH and simplicity of every nontrivial zero.
\end{proposition}

\begin{proof}
We use the Mellin form of Landau's oscillation argument. Goldston and Suriajaya~\cite[Section~4]{GSC} apply this method to a Ces\`aro mean of the prime-pair singular series. Here we first pass from primorials to the continuous kernel in~\eqref{eq:mel}.

\emph{The sampling step.}
When the next prime \(p\) enters the primorial, \(L\) increases by \(L/(p-1)\), exponentially small in \(L\) since \(L\asymp\log p\). For any \(u\) between two consecutive values, \(H_5(u)=H_5(L)+O(1/(p-1))\) by~\eqref{eq:deriv}. The unconditional comparison preceding~\eqref{eq:Gremainder} therefore gives, uniformly between these values, for each fixed integer \(d\ge1\),
\[
 \frac{L^{7/4}\mathcal E(Z)}{(\log L)^{d-1}}
 =\frac{15}{64}\frac{u^{3/4}H_5(u)}{(\log u)^{d-1}}+o(1).
\]
Indeed the scaled error is \(O(L^{-1/4}b^{14})=o(1)\), and replacing the powers of \(L\) and \(\log L\) costs \(o(1)\) since \(H_5(L)=O(1+\log L)\).

\emph{Continuation from the real axis.}
For \(\re s>0\) put \(F(s)=\int_1^\infty H_5(u)u^{-s-1}\dint u\). Splitting~\eqref{eq:mel} at one gives, initially for \(\re s>1\),
\[
 F(s)=\mathcal M(s)-\int_0^1 G(u)u^{-s-1}\dint u
       +\frac85\left(\frac1{s^2}+\frac{\log(2\pi/5)}s\right).
\]
The integral over \((0,1)\) is entire by exponential decay. This continues \(F\) meromorphically to \(\re s>-1\). It is regular on the real interval \((-1,\infty)\). The pole at one cancels, the polar part at zero cancels by \(\lambda_5=(\log 5)/4\), and \(\zeta(2s+2)\) has no real zero there. Its pole at \(s=-1/2\) gives a zero of the reciprocal.

We use Landau's lemma~\cite[Lemma~15.1]{MVbook} in the form of~\cite[Lemma~4.1]{GSC}, with the variable shifted by one. Let \(g\ge0\) be locally piecewise continuous on \([U,\infty)\), \(U\ge1\). If its Mellin integral against \(u^{-s-1}\dint u\) converges for large real \(s\) and continues analytically along \((\sigma_*,\infty)\), it converges absolutely for \(\re s>\sigma_*\). Indeed, a finite abscissa of convergence would be a real singularity.

\emph{The converse.}
Put \(\beta=-3/4\). The asserted bound for one sign implies \(\xi H_5(u)\le A'_\eps u^{\beta+\eps}\) for large \(u\) by the sampling step with \(d=1\). Apply this lemma to \(A'_\eps u^{\beta+\eps}-\xi H_5(u)\) on that tail. Its transform is regular on the real interval \((\beta+\eps,\infty)\), so \(F\) is holomorphic throughout \(\re s>\beta+\eps\). Letting \(\eps\) decrease gives holomorphy in \(\re s>\beta\).

If RH fails, choose a zero \(\rho\) to the right of the critical line of least positive imaginary part. Such a choice is possible by symmetry, discreteness and the absence of real zeros in \((0,1)\). At \(s_*=\rho/2-1\) the denominator in~\eqref{eq:mel} vanishes. The functional equation excludes a zero of \(\zeta(s_*)\). If \(\zeta(\rho/2)=0\), then \(1-\overline{\rho}/2\) would be a zero to the right of the critical line at half the height.

The factor \(E_5(s)\) is nonzero for \(-3/4\le\re s\le-1/2\). At \(\ell\ne5\) a local numerator could vanish only if \(\ell^{-s}=\ell\) or \(\ell^{-s}=2-\ell\). The first equality is impossible in absolute value. The second fails for \(2,3\), and \(\ell-2>\ell^{3/4}\) for \(\ell\ge7\). The separate factor at five is nonzero. Absolute convergence rules out further zeros of the product. Neither \(\Gamma(s_*)\) nor \(5^{1-s_*}-1\) vanishes. This gives a pole of \(F\) in \(\re s>\beta\), a contradiction. The forward implication is Theorem~\ref{th:rh}.

\emph{Both signs at the endpoint.}
Assume RH. At \(s_\rho=\beta+i\tau\), \(\tau=\operatorname{Im}\rho/2\ne0\), the same nonvanishing argument applies since \(\re(\rho/2)=1/4\). Thus \(F\) and \(\mathcal M\) have a pole of order exactly \(d\) there, with the same leading coefficient. In particular for a simple zero
\[
 C_\rho=
 \frac{\Gamma(s_\rho)(5^{1-s_\rho}-1)\zeta(s_\rho)\zeta(s_\rho+1)E_5(s_\rho)}
      {2\zeta'(\rho)} .
\]
Suppose the claimed lower bound fails for one sign. By the sampling step there are \(0<c<|C_\rho|/(d-1)!\) and \(U>1\) such that \(c u^\beta(\log u)^{d-1}-\xi H_5(u)\ge0\) for \(u\ge U\). Its Mellin transform \(J(s)\) over that tail converges absolutely for \(\re s>\beta\) by~\eqref{eq:Gremainder}, and
\[
 J(s)=\frac{c(d-1)!}{(s-\beta)^d}-\xi F(s)+\text{an entire function}.
\]
For \(\sigma>0\), positivity gives
\(\left|J(\beta+\sigma+i\tau)\right|\le J(\beta+\sigma)\).
Multiply by \(\sigma^d\) and let \(\sigma\downarrow0\). Since \(F\) is regular at \(\beta\), this gives \(|C_\rho|\le c(d-1)!\), a contradiction.

If RH fails, for each sign the limsup of \(\xi L^{7/4}\mathcal E(Z)\) must be \(+\infty\), since a finite upper bound would imply RH. This proves the unconditional oscillation assertion. A one-sided endpoint bound forces RH and the inequality for \(d\ge2\) then excludes multiple zeros.
\end{proof}

The choice of five matters in the converse. If \(5\nmid q\), the local factor of \(E_q\) at five vanishes when \(5^{-s}=-3\). Such a zero, on \(\re s=-\log 3/\log 5\), could cancel a pole of \(1/\zeta(2s+2)\). The forward estimate~\eqref{eq:Uexp} needs only an upper bound for \(E_q\).

\subsection{Constant patterns of any fixed length}\label{sec:runs}
We first count overlapping blocks, with no restriction on either neighbor. Recall the definition from Section~\ref{sec:main} and write \(h_n\) for the harmonic numbers, so that
\[
 D_{q,r}(Z)=\sum_{a\in\U}P_L(a,\ldots,a),\qquad
 h_n=\sum_{k=1}^n k^{-1},\quad h_0=0.
\]
Put \(\eta_r=(r-1)h_{r-2}-(r-2)\) and define
\begin{align*}
 B_{q,r}(L)&=m^{1-r}\left[1-\frac{m-1}{2L}
 \big((r-1)\log(2\pi L)+\eta_r\big)
 +\frac{m(r-1)}{2L}(\log q-\lambda_q)\right],\\
 R_{q,r}(Z)&=D_{q,r}(Z)-B_{q,r}(L).
\end{align*}

\begin{theorem}[Constant patterns]\label{th:runs}
Fix \(q\ge3\), \(r\ge2\) and a sign \(\xi\in\{-1,1\}\).
\begin{enumerate}
\item Under RH, \(R_{q,r}=O_{q,r,\eps}(L^{-7/4+\eps})\) for every \(\eps>0\).
\item If \(5\mid q\), RH is equivalent to the following assertion for the chosen sign. For every \(\eps>0\) there is a constant \(C_{q,r,\eps}\) such that
\[
 \xi R_{q,r}(Z)\le C_{q,r,\eps} L^{-7/4+\eps}
 \quad\text{for all sufficiently large } Z.
\]
\item Unconditionally,
$\limsup_{Z\to\infty}\xi L^{7/4}R_{q,r}(Z)>0$.

\end{enumerate}
\end{theorem}
For $r=2$, $\eta_2=0$ and $B_{q,2}=B_q$ in~\eqref{eq:Bq}.
For three equal residues modulo five the reference term simplifies to
\[
 B_{5,3}(L)=\frac1{16}\left[1-\frac{3}{2L}
 \left(2\log(2\pi L/5)+1\right)\right].
\]

\begin{proof}
With $g_j$ as in~\eqref{eq:K}, set
\[
 U_{d,j}(u)=\sum_{h\ge1} S_d(h)g_j(h/u),\quad
 G_{q,r}(u)=\sum_{j=0}^{r-2}(r-1-j)
 \big[qU_{q,j}(u/q)-U_{1,j}(u)\big].
\]
For fixed $j$, the kernel matrix has entries $K_j(d-c;u)$ from~\eqref{eq:K}.
Double centering gives trace $mK_j(0;u)-m^{-1}\sum_{c,d\in\U}K_j(d-c;u)$.
Using~\eqref{eq:aq} and \(S_q(qh)=S_q(h)\), we obtain
$mU_{q,j}(u/q)-(m/q)U_{1,j}(u)$.
There are $r-1-j$ pairs at separation $j+1$. Theorem~\ref{th:pair} gives
\[
 D_{q,r}=m^{1-r}\big[1+G_{q,r}(L)/L\big]+O_{q,r}(L^{-2}\log^{14}L).
\]
With $(s)_j$ the rising factorial, including $(s)_0=1$, put
\[
 W_r(s)=\sum_{j=0}^{r-2}(r-1-j)\frac{(s)_j}{j!}
 =\frac{(s+2)_{r-2}}{(r-2)!}.
\]
Indeed both sides are the coefficient of $x^{r-2}$ in
$(1-x)^{-2}(1-x)^{-s}$. Hence $W_r(0)=r-1$, $W'_r(0)=\eta_r$,
and all its zeros are at negative integers at most $-2$.

For $\re s>1$ the transform $\int_0^\infty G_{q,r}(u)u^{-s-1}\,du$ is given by
\begin{equation}\label{eq:runmellin}
 \mathcal{M}_{q,r}(s)=W_r(s)\Gamma(s)\frac{\zeta(s)\zeta(s+1)}{\zeta(2s+2)}
 E_q(s)\left(q^{1-s}-\prod_{p\mid q}r_p(s)\right),
\end{equation}
\[
 r_p(s)=\frac{p(p-2+p^{-s})}{(p-1)^2}.
\]
Indeed the transform of $g_j(h/u)$ is $h^{-s}\Gamma(s+j)/j!$.
Equation~\eqref{eq:E} gives $E_1=E_q\prod_{p\mid q}r_p$
by multiplication of the local factors, including at a zero.

Since $r_p(1)=1$, the pole at one disappears. The polar part at zero
before multiplication by $W_r$ is
\[
 -\frac{m-1}{2s^2}+
 \frac{m(\log q-\lambda_q)-(m-1)\log(2\pi)}{2s}.
\]
Consequently the residue of $\mathcal{M}_{q,r}(s)u^s$ at zero is
$\Pi_{q,r}(u)=u(m^{r-1}B_{q,r}(u)-1)$.
Under RH, shift the inversion contour to $\re s=-3/4+\eps$ for $0<\eps<1/4$.
The bound for $1/\zeta$ in the proof of Theorem~\ref{th:rh} and Stirling's formula absorb the fixed
polynomial $W_r$. The integral is $O(u^{-3/4+\eps})$, proving part 1.

Set $\beta=-3/4$ and $\mathcal H=G_{q,r}-\Pi_{q,r}$. Unconditionally we may shift to $\re s=-1/4$. Stirling's formula permits differentiation under the integral, which inserts $s/u$. Since
\[
 \operatorname*{Res}_{s=0}\big(s\mathcal M_{q,r}(s)u^{s-1}\big)=\Pi'_{q,r}(u),
\]
only the shifted integrals remain in $\mathcal H$ and $\mathcal H'$. Thus $\mathcal H(u)=O(u^{-1/4})$ and $\mathcal H'(u)=O(u^{-5/4})$ for $u\ge2$.
When the next prime \(p\) enters the primorial, the increment \(L/(p-1)\) is exponentially small in \(L\) by Mertens' theorem.
For $u$ between successive samples and every fixed integer $d\ge1$,
\[
 \frac{L^{7/4}R_{q,r}}{(\log L)^{d-1}}
 =m^{1-r}\frac{u^{3/4}\mathcal H(u)}{(\log u)^{d-1}}+o(1).
\]
Here $L$ is the smaller sample. The scaled error from Theorem~\ref{th:pair} is $O_{q,r,d}(L^{-1/4}(\log L)^{15-d})=o(1)$.
The transform $F(s)=\int_1^\infty \mathcal H(u)u^{-s-1}\,du$ continues
meromorphically to $\re s>-1$ by subtracting from $\mathcal{M}_{q,r}$ the entire
integral of $G_{q,r}$ over $(0,1)$ and the polar part at zero.
As in Proposition~\ref{pr:front}, the pole at one cancels and \(1/\zeta(2s+2)\) is regular for real \(s>-1\). Thus \(F\) is regular throughout the real interval \((-1,\infty)\).

\emph{Nonvanishing in the strip.} For $a=-\re s\in[1/2,3/4]$, $|r_p(s)|\le p(p-2+p^a)/(p-1)^2
\le p^{1+a}$, strictly for odd $p$. For powers of two $q\ge4$,
$2^{1+a}<q^{1+a}$. Thus the parenthesis in $\mathcal{M}_{q,r}$ never vanishes
there. The absolutely convergent product $E_q$ can vanish there only if
$p^{-s}=p$ or $2-p$ at $p\nmid q$. The first is impossible, and the second
requires $p=5$ since $p-2>p^{3/4}$ for $p\ge7$.
On $\re s=\beta$ even this zero is excluded by $5^{3/4}\ne3$.

\emph{The converse.} By the sampling formula, the one-sided estimate in part 2 gives a nonnegative tail $Cu^{\beta+\eps}-\xi \mathcal H(u)$.
Its transform differs from $C/(s-\beta-\eps)-\xi F(s)$ by an entire function. Landau's lemma, as used in Proposition~\ref{pr:front}, implies holomorphy of $F$ for $\re s>\beta+\eps$, hence for
$\re s>\beta$. If RH fails, choose a zero $\rho$ to the right of the critical line of least positive
height. At $s_\rho=\rho/2-1$, $\zeta(s_\rho)\ne0$ by the functional equation,
and $\zeta(\rho/2)\ne0$ since otherwise $1-\bar\rho/2$ is a zero to the right of the critical line at half the height. For $5\mid q$ this gives a pole, proving part 2.

\emph{Oscillations.} Under RH each nontrivial zero $\rho$ of multiplicity $d$ gives a pole of order $d$ at $s_\rho$ because $\zeta(\rho/2)\ne0$. Part~3 needs only one pole, which we can locate without RH. The first zero $\rho_1=1/2+14.134725\ldots\,i$ is simple~\cite[Section~4]{GSC}. Since $\rho_1/2=1/4+7.06736\ldots\,i$ lies off the critical line within the range verified by Platt and Trudgian~\cite[Theorem~1]{PT}, $\zeta(\rho_1/2)\ne0$. For any such pole on \(\re s=\beta\), put \(C=\lim_{s\to s_\rho}(s-s_\rho)^d\mathcal M_{q,r}(s)\). We claim that
\[
 \limsup_{Z\to\infty}\frac{\xi L^{7/4}R_{q,r}}{(\log L)^{d-1}}
 \ge \frac{m^{1-r}|C|}{(d-1)!}>0.
\]
If the inequality failed, the sampling formula would give \(cu^\beta(\log u)^{d-1}-\xi\mathcal H(u)\ge0\) for large \(u\) and some \(0<c<|C|/(d-1)!\). Its tail transform $J$ is regular on the real interval $(\beta,\infty)$ because $F$ is regular there. By positivity it converges absolutely for $\re s>\beta$ and equals $c(d-1)!/(s-\beta)^d-\xi F(s)$
up to an entire function. Multiply $|J(s_\rho+t)|\le J(\beta+t)$ by $t^d$
and let $t\downarrow0$. This contradicts $|C|>c(d-1)!$.

This proves part 3. In particular, when \(5\mid q\), a one-sided bound at the exact exponent \(7/4\) implies RH by part 2 and then excludes multiple zeros.
\end{proof}

For \(q=5\) and \(r=2\), the transform here equals \(15/16\) times that in~\eqref{eq:mel}. The factor \(m^{1-r}=1/4\) therefore recovers the normalization \(15/64\) in Proposition~\ref{pr:front}.

\subsection{The local factor at five}\label{sec:obstruction}

Suppose \(5\nmid q\). If \(\zeta(\rho)=0\) and \(\re\rho>1/2\), only two factors in~\eqref{eq:runmellin} can cancel the pole at \(s_\rho=\rho/2-1\). They are the local factor at five and \(\zeta(s+1)\). Write
\[
 \mathcal Z_+=\{\rho:\zeta(\rho)=0,\ 1/2<\re\rho<1\},
 \qquad Tz=1-\overline z/2.
\]
Put
\[
 \alpha_0=2-2\frac{\log 3}{\log 5},\qquad \tau_5=\frac{2\pi}{\log 5},
 \qquad \mathcal L_5=\{\alpha_0+i(2k+1)\tau_5:k\in\Z\}.
\]

Since \(\alpha_0>1/2\), RH gives both \(\mathcal Z_+=\varnothing\) and nonvanishing on \(\mathcal L_5\). All three statements below then hold. We prove their equivalence independently of RH to isolate the role of the local factor at five.

\begin{proposition}[Cancellation criterion]\label{pr:criterion}
Fix \(q\ge3\) with \(5\nmid q\), a length \(r\ge2\) and a sign \(\xi\in\{-1,1\}\).
The following statements are equivalent.
\begin{enumerate}
\item For every \(\eps>0\) there is a constant \(C_{q,r,\eps}\) such that
\(\xi R_{q,r}(Z)\le C_{q,r,\eps}L^{-7/4+\eps}\) for all sufficiently large \(Z\).
\item Every zero in \(\mathcal Z_+\) is simple. For each \(\rho\in\mathcal Z_+\), either \(\rho\in\mathcal L_5\) or \(T\rho\in\mathcal Z_+\).
\item For every fixed \(q'\ge3\) with \(5\nmid q'\), every fixed \(r'\ge2\) and every \(\eps>0\),
\(R_{q',r'}(Z)=O_{q',r',\eps}(L^{-7/4+\eps})\).
\end{enumerate}
Under these conditions each \(\rho\in\mathcal Z_+\) has the form
\begin{equation}\label{eq:fourlines}
 \rho=\alpha_j+i\,2^j(2k+1)\tau_5,\qquad
 \alpha_{j+1}=2-2\alpha_j,\quad 0\le j\le3,\quad k\in\Z.
\end{equation}
For every \(q\ge3\), including multiples of five, the one-sided bound with \(\eps=0\) implies simplicity of all nontrivial zeros of \(\zeta\).
\end{proposition}

\begin{proof}
\emph{Necessity.}
Assume part~1 for the given \(q\) with \(5\nmid q\). The sampling and positivity arguments of Theorem~\ref{th:runs} make \(F\) holomorphic in \(\re s>-3/4\). At \(s_\rho=\rho/2-1\) for \(\rho\in\mathcal Z_+\), the factors \(W_r(s_\rho)\), \(\Gamma(s_\rho)\), \(\zeta(s_\rho)\) and the parenthesis in~\eqref{eq:runmellin} are nonzero. At five the numerator in~\eqref{eq:E} is \((3+x)(5-x)/16\), where \(x=5^{-s_\rho}\). Since \(5^{1/2}<|x|<5^{3/4}\), only the simple root \(-3\) is possible. The local denominator is nonzero. Thus \(E_q(s_\rho)=0\) precisely when \(\rho\in\mathcal L_5\), and this zero is simple.

Write \(\nu(z)\) for the order of vanishing of \(\zeta\) at \(z\). The functional equation and conjugation give \(\nu(\rho/2)=\nu(1-\rho/2)=\nu(T\rho)\). Thus removability is equivalent to
\begin{equation}\label{eq:descent}
 \nu(\rho)\le\ind_{\rho\in\mathcal L_5}+\nu(T\rho).
\end{equation}
Since \(Tz-2/3=-\overline{(z-2/3)}/2\), the iterates \(T^j\rho\) stay in the right half of the strip and tend to \(2/3\), where \(\zeta\) is nonzero. Stop at the first iterate which is not a zero. Among the zeros in this chain at most one belongs to \(\mathcal L_5\), since the imaginary part halves at each step and two odd integers cannot have ratio \(2^j\) for \(j\ge1\). Summing~\eqref{eq:descent} along the chain gives \(\nu(\rho)\le1\). Since \(\nu(\rho)\ge1\), one of the zeros must lie in \(\mathcal L_5\). Applying~\eqref{eq:descent} at \(\rho\) gives the alternative in part~2.

Let \(j\) be the index of the unique zero on this chain in \(\mathcal L_5\). Reversing the iteration gives the formula for \(\rho\) in~\eqref{eq:fourlines}. The first four real parts are approximately
\[
 0.634787611,\qquad 0.730424778,\qquad 0.539150444,\qquad 0.921699112.
\]
The bounds \(5^{6826}<3^{10000}<5^{6827}\) already give \(1/2<\alpha_j<1\) and \(\alpha_j\ne3/4\) for \(0\le j\le3\), while \(\alpha_4<1/2\). If \(j\ge4\), then \(\re(T^{j-4}\rho)=\alpha_4<1/2\), a contradiction. Thus \(j\le3\), with zeros at every iterate through \(T^j\rho\).

\emph{Sufficiency.}
Assume part~2. It implies~\eqref{eq:descent} at every \(\rho\in\mathcal Z_+\). For any \(q\ge3\) coprime to five, write \(w=2s+2\) and set
\[
 N_q(w)=\zeta(w/2)E_q(w/2-1).
\]
The quotient \(N_q(w)/\zeta(w)\) is regular in \(\re w>1/2\) except for the pole of \(\zeta(w/2)\) at \(w=2\). At \(w=1\) the reciprocal of zeta has a zero.

For the contour shift fix \(0<\delta<1/4\). On the disk of radius \(R=3/2-\delta\) about \(w_0=2+it\), for large \(|t|\), both \(N_q\) and \(\zeta\) are holomorphic and bounded by \(M=(2+|t|)^C\) for a fixed sufficiently large \(C\). This follows by partial summation and the absolute convergence in~\eqref{eq:E}. With \(z=(w-w_0)/R\), let
\[
 B(z)=\prod_a\frac{z-a}{1-\overline a z},
\]
where \(a\) ranges over the zeros of \(\zeta(w_0+Rz)\) in \(|z|<1\), counted with multiplicity. By~\eqref{eq:descent} both \(N_q/B\) and \(\zeta/B\) are holomorphic in the disk. Only interior zeros enter the finite product \(B\), so \(|B|=1\) on the circle even at a boundary zero of \(\zeta\). The maximum principle bounds both quotients by \(M\). Moreover \(\zeta/B\) is zero-free in the open disk and its modulus at the center is at least \(|\zeta(w_0)|\gg1\). Harnack's inequality applied to
\(\log(2M)-\log|\zeta/B|\) bounds this positive harmonic function by \(O_\delta(\log(2+|t|))\) on \(|w-w_0|\le R-\delta\). Hence \((N_q/B)/(\zeta/B)\) has at most polynomial growth for \(1/2+2\delta\le\re w\le2\). The Euler product for the denominator gives the same conclusion for \(2\le\re w\le6\) at large height.

In~\eqref{eq:runmellin}, the pole at \(w=2\) contributes to the polar part at \(s=0\), and the pole at \(s=1\) cancels as before. Stirling's formula now permits the shift to \(\re s=-3/4+\delta\). Taking \(\delta<\eps\) proves part~3, which implies part~1.

\emph{The exact exponent.}
For \(5\mid q\) the last assertion follows from Theorem~\ref{th:runs}. Otherwise an estimate with \(\eps=0\) implies part~1 and hence simplicity off the critical line by part~2 and symmetry. If \(\re\rho=1/2\), a zero at \(\rho/2\) would give a zero at \(T\rho\) of real part \(3/4\), excluded by~\eqref{eq:fourlines}. Also \(E_q(s_\rho)\ne0\) on \(\re s_\rho=-3/4\) by the local inequalities in Theorem~\ref{th:runs} and \(5^{3/4}\ne3\). Thus \(F\) has a pole of order \(\nu(\rho)\) at \(s_\rho\). Put \(\beta=-3/4\). The sampling formula gives a nonnegative tail \(Cu^\beta-\xi \mathcal H(u)\). Its transform \(J\) converges absolutely for \(\re s>\beta\) by the positivity argument, and differs from \(C/(s-\beta)-\xi F(s)\) by an entire function. Since \(F\) is regular at the real point \(\beta\),
\[
 |J(s_\rho+t)|\le J(\beta+t)=O(1/t)\qquad(t\downarrow0).
\]
This excludes \(\nu(\rho)>1\).
\end{proof}

Consequently, under the one-sided bound of part~1, RH is equivalent to \(\zeta(\rho)\ne0\) for every \(\rho\in\mathcal L_5\). Indeed, each nonempty chain of exceptional zeros must meet that set. The cancellation argument alone does not exclude such a chain.

The exact exponent has a further consequence. If any nontrivial zero is multiple, then for every \(q\ge3\), \(r\ge2\) and either sign \(\xi\),
\[
 \limsup_{Z\to\infty}\xi L^{7/4}R_{q,r}(Z)=+\infty .
\]
Otherwise that sign would satisfy the bound with \(\eps=0\).

\subsection{Maximal runs}\label{sec:maximal}

A constant block of length \(r\) can occur at several positions in one run. We now count a run only at its first position. Reading indices cyclically, write \(D_{q,r}^{[0]}=D_{q,r}\) and put
\begin{align*}
 D_{q,r}^{[1]}&=\PP(Y_0\ne Y_1=\cdots=Y_r),\\
 D_{q,r}^{[2]}&=\PP(Y_0\ne Y_1=\cdots=Y_r\ne Y_{r+1}).
\end{align*}
These events record starts of runs of length at least \(r\) and exactly \(r\), respectively.

All three frequencies are per survivor. By cyclic invariance the two possible extensions of the block each have probability \(D_{q,r+1}\), and their intersection has probability \(D_{q,r+2}\). Thus
\begin{equation}\label{eq:maximal}
 D_{q,r}^{[e]}=\sum_{j=0}^e(-1)^j\binom ej D_{q,r+j}.
\end{equation}
Define \(B_{q,r}^{[e]}\) by the same differences of \(B_{q,r+j}\) and put
\(R_{q,r}^{[e]}=D_{q,r}^{[e]}-B_{q,r}^{[e]}(L)\).
The leading term of \(B_{q,r}^{[e]}\) is \(m^{1-r}(1-1/m)^e\).

\begin{corollary}[Run lengths]\label{co:maximal}
For either \(e=1\) or \(e=2\), Theorem~\ref{th:runs} and Proposition~\ref{pr:criterion} hold with \(R_{q,r}^{[e]}\) in place of \(R_{q,r}\). In particular, let \(5\mid q\) and fix \(r\ge2\) and a sign \(\xi\in\{-1,1\}\). Then RH is equivalent to \(\xi R_{q,r}^{[2]}\le C_{q,r,\eps}L^{-7/4+\eps}\) for every \(\eps>0\) and all sufficiently large \(Z\).
\end{corollary}

\begin{proof}
The upper bound under RH follows by taking differences. For the converse and the oscillations we check that the differences preserve each nonreal pole. For \(e=0,1,2\), put
\[
 G_{q,r}^{[e]}(u)=\sum_{j=0}^e(-1)^j\binom ej m^{-j}G_{q,r+j}(u).
\]
Then the explicit pair term is
\begin{equation}\label{eq:runT}
 T_{q,r}^{[e]}(u)=m^{1-r}\left[(1-1/m)^e+G_{q,r}^{[e]}(u)/u\right],
 \qquad D_{q,r}^{[e]}=T_{q,r}^{[e]}(L)+O_{q,r}(L^{-2}b^{14}).
\end{equation}
In~\eqref{eq:runmellin} only \(W_r\) changes. Write \(x=s+r\). Since \(W_{r+1}/W_r=x/(r-1)\) and \(W_{r+2}/W_r=x(x+1)/(r(r-1))\), the two replacements are
\begin{align*}
 W_r^{[1]}(s)&=W_r(s)\left(1-\frac{x}{m(r-1)}\right),\\
 W_r^{[2]}(s)&=W_r(s)\frac{x^2+(1-2mr)x+m^2r(r-1)}{m^2r(r-1)}.
\end{align*}
The quadratic has discriminant \(1+4mr(m-1)>0\). Since \(W_r\) has only real zeros, both new multipliers have only real zeros as well. In particular they are nonzero at \(s_\rho\) for every nontrivial zero \(\rho\) of \(\zeta\).

After multiplication by \(u^s\), linearity gives the residue at zero as
\(u(m^{r-1}B_{q,r}^{[e]}(u)-(1-1/m)^e)\).
Subtracting it gives the same sampling and derivative estimates as in Theorem~\ref{th:runs}. Applying positivity to this combined remainder preserves the pole test for a one-sided estimate, including~\eqref{eq:descent} when \(5\nmid q\). The first simple zero still gives both oscillations. The contour estimate and the argument for the exact exponent are unchanged.
\end{proof}

\begin{remark}[Cancellation of the logarithmic term]
At the origin the multipliers are
\[
 W_r^{[1]}(0)=\frac{r(m-1)-m}{m},\qquad
 W_r^{[2]}(0)=\frac{(m-1)\big(r(m-1)-(m+1)\big)}{m^2}.
\]
The units pair as \(a,-a\) for \(q\ge3\), so \(m\) is even. For a zero at the origin we need \((r-1)(m-1)=1\) or \(2\), respectively. Since \(m-1\) is odd, both cases force \(m=2\), equivalently \(q\in\{3,4,6\}\). The pairs \((r,e)\) are \((2,1)\) and \((3,2)\). For \(m=2\) we have
\[
 W_2^{[1]}(s)=-s/2,\qquad W_3^{[2]}(s)=s(s+2)(s-5)/24.
\]
The double pole at zero becomes simple. The logarithmic term and the term involving \(\log q-\lambda_q\) both vanish. Taking differences in~\eqref{eq:maximal} gives
\[
 B_{q,2}^{[1]}(L)=\frac14+\frac{1}{8L},\qquad
 B_{q,3}^{[2]}(L)=\frac1{16}+\frac{5}{96L}.
\]
For \(0<\eps<1/2\) we can shift unconditionally to \(\re s=-1/2+\eps\) in the inversion of~\eqref{eq:runmellin} with either multiplier, since \(\re(2s+2)>1\) throughout the shift. By~\eqref{eq:runT} the resulting error in each frequency is \(O_{q,\eps}(L^{-3/2+\eps})\). Thus both frequencies eventually exceed their limiting values, while the errors about the displayed terms still oscillate in both directions.
\end{remark}

\subsection{The remainder for individual patterns}\label{sec:individual}
Fix \(q\ge3\), \(r\ge2\) and \(\eta>0\). In this subsection, for large \(L\) put
\[
 v=\log\log L,\qquad \Phi(v)=\frac{v\log v}{\log\log v},\qquad
 \mathcal R_\eta(L)=L^{-7/4}\exp\!\left((\tfrac12+\eta)\Phi(v)\right).
\]
\begin{refined}[Individual patterns]\label{th:refined}
Assume GRH for Dirichlet \(L\)-functions in the form stated in~\cite{GRH}. With the coefficients of Corollary~\ref{co:A}, we have
\[
 \left|P_L(\aares)-m^{-r}\left(1+\frac{c_1\log L+c_2}{L}\right)\right|
 \le \mathcal R_\eta(L)
\]
uniformly in \(\aares\in\U^r\) for all sufficiently large cycle values of \(L\).
The same bound holds with \(\mathcal T_L(\aares)\) in place of \(P_L(\aares)\)
for all sufficiently large real \(L\).
\end{refined}
Since \(\Phi(v)=o(\log L)\),
\(\mathcal R_\eta(L)=o(L^{-7/4+\eps})\) for every fixed \(\eps>0\).
The factor \(L^{7/4}\mathcal R_\eta(L)\) still exceeds every fixed power of
\(\log L\) eventually, since \(\Phi(v)/v\to\infty\).

\begin{proof}
For \(Q\mid q\), including \(Q=1\), let \(\psi\) be the primitive character of conductor \(d_\psi\) inducing the pointwise square \(\chi^2\bmod Q\) from Lemma~\ref{le:mellin}. We use only the primitive case of the nonvanishing theorem in~\cite{GRH}.\footnote{\raggedright In commit \texttt{72fead10}, \texttt{Main.lean} proves \texttt{LFunction\_ne\_zero\_of\_half\_lt\_re}. Its type, \texttt{DirichletLNonvanishingRightOfHalf} in \texttt{Statements.lean}, asserts for every positive modulus \(D\), every Dirichlet character \(\xi\bmod D\) and every \(w\in\mathbb C\) that \(\re w>1/2\) and \((\xi\ne1\ \text{or}\ w\ne1)\) imply \(L(w,\xi)\ne0\). See~\cite{Suth} for the verification of this edition.}
Indeed,
\[
 L(w,\chi^2)=L(w,\psi)\prod_{\substack{p\mid Q\\p\nmid d_\psi}}(1-\psi(p)p^{-w}).
\]
The finite factors have zeros only on \(\re w=0\). Hence \(1/L(w,\chi^2)\) is holomorphic in \(\re w>1/2\), with a simple zero at \(w=1\) if \(\chi^2\) is principal, since then \(L(w,\psi)=\zeta(w)\).

Put \(x_p=\chi(p)p^{-s-1}\). Factoring as in LOS~\cite[Section~3, after (3.1)]{LOS}
gives
\[
 A_{q,\chi}(s)=\frac{1}{L(2s+2,\chi^2)}
 \prod_{p\mid q}(1+x_p)^{-1}
 \prod_{p\nmid q}\frac{1-(1-\chi(p)p^{-s})^2/(p-1)^2}{1-x_p^2}.
\]
This holds by multiplication for \(\re s>1\), even if \(\chi(p)=0\).
For \(p\nmid q\) the last local factor equals
\[
 1-\frac{1}{(p-1)^2}+\frac{2p x_p}{(p-1)^2(1+x_p)}.
\]
For \(\sigma=\re s\ge-1+\kappa\), with \(\kappa>0\), we have
\(|1+x_p|\ge1-2^{-\kappa}\), so this is \(1+O_\kappa(p^{-2}+p^{-2-\sigma})\).
Both products are holomorphic for \(\re s>-1\) and bounded on each such
closed half-plane.

\emph{Local zero counts.}
Let \(f=L(\cdot,\psi)\) as above,
with \(f=\zeta\) for conductor one. The extra Euler factors of \(L(w,\chi^2)\)
are bounded away from zero in \(\re w\ge1/2\). The nonvanishing theorem
and functional equation place all nontrivial zeros of \(f\) on the critical line.
Put \(T=3+|t|\). Let \(n_f(t,h)\) count their ordinates in \([t-h,t+h]\)
with multiplicity.

Off these ordinates at large heights, write \(S_f(t)=\pi^{-1}\arg f(1/2+it)\),
continuing the argument horizontally from \(+\infty\). Carneiro, Chandee
and Milinovich~\cite[Theorems~1 and~5, (4.4) and Example~8]{CCM} give
\(\left|S_f(t)\right|\le(1/4+o_q(1))\log T/\log\log T\), since the
Ramanujan parameter is zero. For negative heights use the conjugate character.
Let \(\theta_f\) be a continuous argument of the conductor and gamma factors.
Up to a constant phase the completed function is real on the critical line.
Thus \(\theta_f+\pi S_f\) is constant between zeros and jumps by \(d\pi\)
at a zero of order \(d\). Taking exterior limits and using Stirling's formula
for \(\theta_f'\) gives, uniformly for \(0<h\le1\) as \(|t|\to\infty\),
\[
 \begin{aligned}
 n_f(t,h)&=\frac{\theta_f(t+h)-\theta_f(t-h)}{\pi}
            +S_f((t+h)^+)-S_f((t-h)^-)\\
 &\le \frac h\pi\log T+O_q(h)
  +\left(\tfrac12+o_q(1)\right)\frac{\log T}{\log\log T}.
 \end{aligned}
\]

\emph{The reciprocal near the critical line.}
Uniformly for \(v\ge3\) and \(t\in\mathbb R\),
\[
 \log\frac1{|f(1/2+\ee^{-v}+it)|}\le I_f(t,v)+O_q(\log T),
 \qquad I_f(t,v)=\int_0^v n_f(t,\ee^{-u})\dint u .
\]
For \(|t|\ge4\), partial summation bounds \(f\) by a power of \(T\) on
the disk of radius \(1.95\) about \(2+it\). At the center its modulus is
bounded below by the Euler product. Jensen's formula gives \(O_q(\log T)\)
zeros in the concentric disk of radius \(1.90\). Divide out the Blaschke
product on this smaller disk for its interior zeros. As in Proposition~\ref{pr:criterion},
the maximum principle and Harnack's inequality bound the modulus of the
quotient below by \(T^{-O_q(1)}\) up to radius \(1.75\).

There each factor has modulus comparable to the distance to its zero.
All zeros with \(|t-\gamma|\le1\) lie within radius \(\sqrt{13}/2<1.90\)
of the center. Their distances to the evaluation point are
\((\ee^{-2v}+(t-\gamma)^2)^{1/2}\). Hence their total contribution to the
logarithm of the reciprocal, up to \(O_q(\log T)\), is
\[
 \sum_{|t-\gamma|\le1}\min\!\left\{v,\log\frac1{|t-\gamma|}\right\}
 =\int_0^v n_f(t,\ee^{-u})\dint u ,
\]
where each \(\gamma=t\) contributes \(v\). The remaining factors cost
\(O_q(\log T)\) in total. For \(|t|\le4\), divide out the zeros with
\(|\gamma|\le5\). On \(1/2\le\re w\le1/2+\ee^{-3}\), \(|\Im w|\le4\),
the resulting quotient is continuous and bounded away from zero.

\emph{Contour shift.}
In Lemma~\ref{le:mellin} shift to \(\re s=-3/4+\ee^{-v}/2\) and put
\(w=2s+2\), \(t=\Im w\). Only \(s=1,0\) can contribute residues. For each
fixed \(v\) the same disk argument gives polynomial growth of the reciprocal
on \(1/2+\ee^{-v}\le\re w\le2\), with exponent depending on \(v\).
Further right use the Euler product. We first fix \(L\), hence \(v\), and let the height of the rectangle tend to infinity. The numerator factors grow at most polynomially in this strip, so Stirling's formula makes the horizontal integrals tend to zero. We then estimate the new vertical integral as \(L\) grows.
On the new line \(L^{\ee^{-v}/2}=\ee^{1/2}\).
By the reciprocal estimate and Stirling's formula, the integral in \(K_j\)
is bounded by \(O_{q,j}(L^{-3/4})\) times a finite sum of integrals of the form
\[
 \int_{\mathbb R}T^{C_{q,j}}\exp\!\left(I_f(t,v)-\pi|t|/4\right)\dint t .
\]
Here \(C_{q,j}\) is independent of \(v\). Since \(n_f(t,1)\ll_q\log T\),
we have \(I_f(t,v)\ll_q v\log T\). For \(|t|>v(\log v)^2\),
\(v\log T/|t|\ll1/\log v\), so the integrand is
\(O_{q,j}(\ee^{-\pi|t|/8})\) for large \(v\). For \(|t|\le\log v\) we get
\(I_f(t,v)\ll_q v\log\log v=o(\Phi(v))\).
In the intervening range \(|t|\to\infty\) uniformly. Integrating the local
count with \(h=\ee^{-u}\) gives
\[
 I_f(t,v)\le O_q(\log T)+\left(\tfrac12+o_q(1)\right)\frac{v\log T}{\log\log T}
 \le\left(\tfrac12+o_q(1)\right)\Phi(v),
\]
since \(\log(v(\log v)^2)\sim\log v\) and \(\log T/\log\log T\) is eventually
increasing. The interval length and polynomial factor add \(O_{q,j}(\log v)\)
to the logarithm of the bound. Applying the projection in~\eqref{eq:proj}
and multiplying by \(q/L\) in~\eqref{eq:C} gives the estimate for
\(\mathcal T_L\). For the cycle, Theorem~\ref{th:pair} adds
\(O_{q,r}(L^{-2}(\log L)^{14})=o(L^{-7/4})\).
The fixed \(\eta>0\) absorbs all constants and the \(o_q(1)\) term for
sufficiently large \(L\).
\end{proof}

\paragraph{When the zeta function suffices.}
For \(q\in\{3,4,6,8,12,24\}\), every unit modulo any divisor of \(q\) has
square one. Thus all character squares are principal and RH suffices for
every pattern at these moduli.

For \((a,\ldots,a)\) the weight \(F_a(c)F_a(d)\) in~\eqref{eq:proj} is
symmetric. Interchanging \(c,d\) sends \(u=d-c\) to \(-u\), so the character
expansion acquires the factor \((1+\overline{\chi(-1)})/2\). Only even
characters remain. For an individual constant pattern it therefore suffices to assume GRH for the primitive characters inducing \(\chi^2\) as \(\chi\) runs through the even characters modulo each \(Q\mid q\).

The first two corrections for these patterns are independent of \(a\).
Indeed \(C_q^+(u)\) depends only on \((q,u)\), including at zero.
Simultaneous multiplication of \(a,c,d\) by a unit preserves this gcd,
the projection weights and the equality indicators of Corollary~\ref{co:A}.
The units act transitively on the possible values of \(a\).
Under this hypothesis, summing the explicit terms as in Theorem~\ref{th:runs} gives
\[
 P_L(a,\ldots,a)=\frac{B_{q,r}(L)}{m}+O_{q,r,\eta}(\mathcal R_\eta(L)).
\]
The remainder may depend on \(a\). For \(q=5\), the only even characters
modulo five are the principal and quadratic characters. Both have principal
square. Classical RH therefore gives
\[
 P_L(a,\ldots,a)=4^{-r}\left[1-\frac{3}{2L}
 \big((r-1)\log(2\pi L/5)+\eta_r\big)\right]+O_{r,\eta}(\mathcal R_\eta(L)).
\]

For the sum over the common residue, RH alone gives, for every fixed \(q\ge3\),
\(r\ge2\) and \(e=0,1,2\),
\[
 T_{q,r}^{[e]}(u)-B_{q,r}^{[e]}(u)=O_{q,r,\eta}(\mathcal R_\eta(u)),
 \qquad R_{q,r}^{[e]}(Z)=O_{q,r,\eta}(\mathcal R_\eta(L)).
\]
Indeed, apply the contour argument above to~\eqref{eq:runmellin} with
\(v=\log\log u\) for any sufficiently large real \(u\). Only \(f=\zeta\)
occurs, and \(W_r\) changes only the power of \(T\) in the integral bound.
Divide by \(u\) for blocks and take the differences in~\eqref{eq:maximal}
for runs. Equation~\eqref{eq:runT} then gives the cycle estimate.
In particular, \(T_{q,2}^{[0]}(u)=T_q^{=}(u)\).

\section{Conditional transfer to primes}\label{sec:trans}

Theorem~\ref{th:pair} concerns a complete sieve period. The comparison inequalities below are unconditional. To deduce asymptotics for primes one must also bound the discrepancies on their right-hand sides. We give two approaches. The first uses signed sums for a pattern and its complement. In this approach the error separates into the width of the counting bounds and an imbalance between the two classes. The second uses a uniform Hardy--Littlewood hypothesis for individual sets of shifts. Neither estimate for primes follows from the cycle theorem.

\subsection{An aggregate discrepancy for the diagonal}\label{sec:two}
Let \(X\) be a large integer, \(L_0=\log X\), and \(b_0=\log L_0\). Take \(H\) to be the least power of two at least \(100L_0 b_0\), and put \(K=\lceil B_0 b_0\rceil\) with \(B_0\) a sufficiently large fixed constant. For \(d\in\{1,5\}\), define
\begin{align}
 M_{d,k}&=\frac1X
 \sum_{\substack{X<p\le2X,\ p,p'\ \mathrm{prime}\\
                 1\le h=p'-p\le H,\ d\mid h}}
 \binom{\pi(p'-1)-\pi(p)}{k},\label{eq:m}\\
 M^*_{d,k}&=\frac1X\int_X^{2X}\frac{\dint y}{(\log y)^{k+2}}
 \sum_{\substack{1\le h\le H\\d\mid h}}
 \ \sum_{\substack{A\subset\{1,\ldots,h-1\}\\|A|=k}}
        \Sd_1(\{0,h\}\cup A).\label{eq:ms}
\end{align}
A summand in~\eqref{eq:m} chooses \(k\) interior primes between two prime endpoints. Further primes in the interval are allowed. The Hardy--Littlewood prediction for these choices gives~\eqref{eq:ms}. Define
\begin{equation}\label{eq:delta}
 \Delta(X)=\max_{d\in\{1,5\}}\sum_{k=0}^K |M_{d,k}-M^*_{d,k}|.
\end{equation}
The absolute value is taken after summation over all configurations of a given order. This discrepancy places no separate bound on the error at any particular distance.

For the transfer it suffices to control two signed sums from below. Let \(J\) be the largest odd integer at most \(K\). Put \(e_{d,k}=M_{d,k}-M^*_{d,k}\) and write
\[
  \mathcal A_d=\sum_{k=0}^J(-1)^k M_{d,k},\qquad
  \mathcal A_d^*=\sum_{k=0}^J(-1)^k M^*_{d,k},\qquad
  s_d=\mathcal A_d-\mathcal A_d^*.
\]
The two classes of gaps, multiples of five and all other gaps, have respective errors \(s_5\) and \(s_1-s_5\). Define
\[
  \Delta_-(X)=\max\{0,-s_5,s_5-s_1\},\qquad
  \Delta_{\rm alt}(X)=\max_{d\in\{1,5\}}
  \left(\left|\sum_{k<K}(-1)^ke_{d,k}\right|+|e_{d,K}|\right).
\]
Since \(J=K-1\) or \(K\), we have \(\Delta_-\le2\Delta_{\rm alt}\le2\Delta\). We use the same odd order in both classes. For related Bonferroni bounds at adjacent orders for interval counts, see Freiberg~\cite[Proposition~7.1]{Frei}.

\begin{proposition}[Quantitative transfer]\label{pr:transfer}
Let \(R_5(X,2X)\) be the proportion of starting primes \(X<p_n\le2X\) for which \(5\mid p_{n+1}-p_n\). Then
\begin{equation}\label{eq:transfer}
 R_5(X,2X)=T_5^{=}(L_0)
       +O\!\left(L_0^{-2}b_0^{14}+L_0\Delta_-(X)\right).
\end{equation}
\end{proposition}

\begin{hypothesis}[HA]
For some fixed \(B_0\) satisfying the truncation condition in the proof of Proposition~\ref{pr:transfer}, \(\Delta(X)\ll L_0^{-3}\) as \(X\to\infty\).
\end{hypothesis}

The factor \(L_0\) in~\eqref{eq:transfer} comes from converting a count per integer to a frequency per prime. Under HA the second error is absorbed by the first. We give weaker sufficient estimates below.

\subsection{The auxiliary model and the truncation order}\label{sec:cut}
Choose \(y\) uniformly on \([X,2X]\), put \(L=\log y\), and let \(W=\exp(\sqrt{L_0})\). Choose the translate uniformly modulo \(\lcm(P_W,q)\), independently of \(y\), to record the full phase modulo \(q\). After sieving up to \(W\), retain survivors independently with probability \(1/(LV(W))\). We take \(q=5\) here and allow any fixed \(q\) in Sections~\ref{sec:HU} and~\ref{sec:aggregate}. For large \(X\) this probability is less than one and \(W\ge z=L^{20}\). Let \(\widetilde M_{d,k}\) be the expected number of choices of a retained endpoint \(h\), with \(1\le h\le H\) and \(d\mid h\), together with a \(k\)-element subset of the retained sites in \((0,h)\). Count a choice only if \(0\) is retained. Other retained sites in \((0,h)\) are allowed.

Given \(y\), the joint retention probability for a set \(D\) of \(j\) distinct shifts is \(L^{-j}\Sd_1^{(W)}(D)\). For \(j=O(b_0)\) and diameter \(O(L_0b_0)\), each prime greater than \(W\) sees \(j\) distinct classes. Completing the Euler product costs a relative error \(O(j^2/W)\) for positive probabilities, and zeros agree. Bounding each probability by one yields
\begin{equation}\label{eq:trunc}
 \sum_{k=0}^K |M^*_{d,k}-\widetilde M_{d,k}|
  \ll (H+1)^{K+2} (K+2)^2/W=o(L_0^{-A})
\end{equation}
for any fixed \(A>0\), since \((K+2)\log(H+1)=O(b_0^2)\).

\begin{lemma}[Binomial moments in the auxiliary model]\label{le:sieve}
Let \(N\) count the retained sites of the auxiliary model in an interval of \(H'\asymp L_0 b_0\) integers. There is a constant \(C_0\), depending on the upper bound for \(H'/(L_0b_0)\), such that
\begin{equation}\label{eq:factorial}
 \E_{\mathrm{aux}}\binom Nj\le\frac{(C_0 b_0)^j}{j!},\qquad 0\le j\le H'.
\end{equation}
\end{lemma}
\begin{proof}
Every translate of the sieve to \(z\) leaves \(M=O(H'/\log H')\) survivors in this interval. To see this, set \(D_0=\lfloor (H')^{1/6}\rfloor\) and \(G_0=\sum_{d\le D_0}\mu^2(d)/\ph(d)\). The function
\[
 G_0^{-1}\sum_{d\le D_0}\frac{\mu(d)}{\ph(d)}
          \sum_{\substack{a\bmod d\\(a,d)=1}} e(an/d)
\]
equals one at every surviving integer \(n\), since the inner sum then equals \(\mu(d)\). Sum the squared modulus over the translated interval. The diagonal contributes \(H'/G_0\). Distinct reduced frequencies are separated by at least \(D_0^{-2}\) modulo one. The sum of the absolute values of the unnormalized coefficients is at most \(D_0\), so the geometric sum bound gives \(O(D_0^4/G_0^2)\) off the diagonal. Finally \(G_0\ge\sum_{n\le D_0}1/n\), by grouping integers by their radical and extending all positive prime exponents to infinity. This proves the claimed bound on \(M\).

Condition on \(y\) and the sieve to \(z\). Since \(H'<z\), any \(j\le M\) distinct survivors occupy \(j\) distinct classes modulo each prime \(\ell>z\). They pass this prime together with probability \(1-j/\ell\le(1-1/\ell)^j\). Multiplying over the primes to \(W\) and including the final thinning bounds their joint retention probability by \(t^j\). Thus the conditional expectation is at most \(\binom Mj t^j\le(Mt)^j/j!\), with \(Mt\ll b_0\). It vanishes for \(j>M\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:transfer}]
\emph{Bounds for prime counts.}
Let \(f_1=(\pi(2X)-\pi(X))/X\) and \(f_5=f_1 R_5(X,2X)\). These counts per integer include gaps exceeding \(H\). For any pair in the window with \(j\) interior primes, its weight in the odd truncation is
\[
 \sum_{k=0}^J(-1)^k\binom jk
  =\begin{cases}
     1 & (j=0),\\
     -\binom{j-1}{J} & (j\ge1).
   \end{cases}
\]
Here \(\binom ab=0\) for \(0\le a<b\). Consequently \(\mathcal A_5\le f_5\) and \(\mathcal A_1-\mathcal A_5\le f_1-f_5\). For \(n_p=\pi(p+H)-\pi(p)\) this gives the exact bounds and their width
\begin{equation}\label{eq:N}
 \begin{aligned}
 \mathcal A_5&\le f_5\le\mathcal A_5+Q,\\
 Q=f_1-\mathcal A_1&=\frac1X
 \sum_{X<p\le2X}\left(\ind_{n_p=0}
             +\binom{(n_p-1)_+}{J+1}\right),
 \end{aligned}
\end{equation}
where \(v_+=\max(v,0)\). Indeed, an empty window loses the entire start. Otherwise the possible right endpoints have \(j=0,\ldots,n_p-1\) and the loss is \(\sum_{1\le j<n_p}\binom{j-1}{J}\). Thus the width measures empty windows and a weighted count of windows containing at least \(J+2\) primes after the start.

\emph{Evaluation of the model sums.}
The magnitude of the truncation error for a given pair is at most \(\binom j{J+1}\). Each choice of \(J+1\) interior sites together with the two endpoints gives a distinct subset of \([0,H]\) of size \(J+3\). Lemma~\ref{le:sieve} therefore gives
\[
 \widetilde M_{d,J+1}\le\frac{(C_0 b_0)^{J+3}}{(J+3)!}\ll L_0^{-4}
\]
when \(B_0\log(B_0/(\ee C_0))>5\), since \(J+3\ge B_0 b_0\). Even if \(J=K\), the extra order \(J+1\) is needed only in the auxiliary model. Combining it with~\eqref{eq:trunc} shows that \(\mathcal A_d^*\) differs by \(O(L_0^{-4})\) from the auxiliary probability that the start is retained and the next retained site has distance at most \(H\) divisible by \(d\).

Uniformly for \(y\in[X,2X]\), we have \(Lb=L_0b_0(1+O(1/L_0))\), so \(50Lb\le H\le 200Lb\) for large \(X\). Thus Lemma~\ref{le:tail} applies with \(C=200\). Place the start at \(x=H\) so that the second half consists of the next \(H\) sites. Dropping the cutoff in the auxiliary probability costs \(O(L_0^{-3}b_0^{10})\), including the probability \(1/L\) of retaining the start. With \(E_0=L_0^{-3}b_0^{14}\), the thinned version of Theorem~\ref{th:pair} and the trace calculation~\eqref{eq:trace} give
\begin{align*}
 \mathcal A_1^*&=\mathcal I_1+O(E_0),&
 \mathcal I_1&=\frac1X\int_X^{2X}\frac{\dint y}{\log y},\\
 \mathcal A_5^*&=\mathcal I_5+O(E_0),&
 \mathcal I_5&=\frac1X\int_X^{2X}T_5^{=}(\log y)\frac{\dint y}{\log y}.
\end{align*}

\emph{Combining the two classes.}
The prime number theorem with its classical error term gives \(f_1=\mathcal I_1+O(E_0)\). In particular \(Q=-s_1+O(E_0)\). Substituting into~\eqref{eq:N} gives, for some constant \(C\),
\[
 s_5-CE_0\le f_5-\mathcal I_5\le s_5-s_1+CE_0 .
\]
Thus \(|f_5-\mathcal I_5|\le\Delta_-+CE_0\). By~\eqref{eq:deriv},
\(\partial_u T_5^{=}(u)=O((1+\log u)/u^2)\), so replacing \(T_5^{=}(\log y)\) inside \(\mathcal I_5\) by \(T_5^{=}(L_0)\) costs \(O(E_0)\). Division by \(f_1\sim1/L_0\) proves~\eqref{eq:transfer}.
\end{proof}

\begin{remark}[The cost of the signed estimate]
The two lower bounds allow cancellation across orders within each class. To measure what they still require, use the identity \(2\max(u,v)=u+v+|u-v|\) with \(u=-s_5\) and \(v=s_5-s_1\). This gives
\[
 2\Delta_-=\bigl(-s_1+|2s_5-s_1|\bigr)_+.
\]
Recall \(E_0=L_0^{-3}b_0^{14}\). Since taking the positive part is \(1\)-Lipschitz and \(-s_1=Q+O(E_0)\) with \(Q\ge0\), we have
\[
 \Delta_-=\frac{Q+|2s_5-s_1|}{2}+O(E_0)
         =\max\{|s_5|,|s_1-s_5|\}+O(E_0).
\]
The last equality follows from \(2\max(|u|,|v|)=|u+v|+|u-v|\). Thus at scales larger than \(E_0\) the two lower bounds together control both signed errors in absolute value.

We have \(Q\le 2\Delta_-+O(E_0)\). Conversely,~\eqref{eq:N} gives
\(\Delta_-\le |f_5-\mathcal I_5|+Q+O(E_0)\). Hence, for \(0\le a<2\), the estimate \(\Delta_-=o(L_0^{-1-a})\) is equivalent to the two requirements
\[
 R_5(X,2X)-T_5^{=}(L_0)=o(L_0^{-a}),
 \qquad Q=o(L_0^{-1-a}).
\]
In particular, at \(a=1\) the discrepancy bound already entails the target asymptotic on dyadic intervals, together with a bound on the truncation loss. At this scale \(B_5\) may replace \(T_5^{=}\) by Lemma~\ref{le:mellin} and~\eqref{eq:trace}. The empty windows in~\eqref{eq:N} are disjoint, so their contribution to \(Q\) is at most \(1/H+1/X=o(L_0^{-1})\). Since \(H\asymp L_0b_0\), this bound is of order \(1/(L_0 b_0)\). It suffices for the empty-window contribution at \(a=0\), but gives no estimate of the required strength for any \(0<a<2\), since \(L_0^a/b_0\to\infty\). The binomial term in~\eqref{eq:N} remains to be controlled even at \(a=0\).
\end{remark}

\subsection{Sufficient error estimates}
Let \(R_5(x)=\pi(x)^{-1}\#\{p_n\le x:5\mid p_{n+1}-p_n\}\). Under HA, with \(L=\log x\), we have
\begin{equation}\label{eq:real}
 R_5(x)=T_5^{=}(L)+O(L^{-2}(\log L)^{14}).
\end{equation}
Indeed, sum over dyadic intervals down to \(\sqrt{x}\). Rounding the endpoints costs \(O(1)\) per interval, and earlier starts are negligible. Changing the argument of \(T_5^{=}\) costs \(O((1+\log L)/L^2)\) by the derivative estimate and the convergence of \(\sum_{j\ge0}(j+1)2^{-j}\).

Under HA and RH, apply Section~\ref{sec:individual} to \(T_5^{=}(L)\) in~\eqref{eq:real}. Since \(L^{-2}(\log L)^{14}=o(L^{-7/4})\), for each fixed \(\eta>0\) we obtain
\begin{equation}\label{eq:realrh}
 R_5(x)=\frac14-\frac{3}{8\log x}\log\frac{2\pi\log x}{5}
   +O_\eta\big(\mathcal R_\eta(\log x)\big).
\end{equation}
Table~\ref{tab:suf} also holds with \(\Delta_{\rm alt}\) or \(\Delta\) in place of \(\Delta_-\). Lemma~\ref{le:mellin} suffices for the first three rows. The last row assumes RH and a weaker discrepancy bound than HA, so it retains the \(L^\eps\) loss.

Under HA, the exact \(O(L^{-7/4})\) error conjectured by LOS~\cite{LOS} for the four pairs \((a,a)\) modulo five would force all nontrivial zeros of \(\zeta\) to be simple. Summing gives \(R_5(x)=B_5(L)+O(L^{-7/4})\) since \(\operatorname{li}(x)/\pi(x)=1+o(L^{-7/4})\) by the classical prime number theorem with remainder. At \(x=\exp(L_Z)\), \(L_Z=P_Z/\ph(P_Z)\), equations~\eqref{eq:real} and~\eqref{eq:trace} give \(R_5(x)-D_5(Z)=o(L_Z^{-7/4})\). Apply Proposition~\ref{pr:front}.

\begin{table}[htbp]\centering\small
\caption{Sufficient bounds for transfer modulo five.}\label{tab:suf}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Conclusion for \(L=\log x\) & Sufficient bound on \(\Delta_-(X)\)\\
\midrule
\(R_5(x)\to1/4\) & \(o(L_0^{-1})\)\\
\(R_5(x)=B_5(L)+o(1/L)\) & \(o(L_0^{-2})\)\\
\(R_5(x)=B_5(L)+O_\eps(L^{-3/2+\eps})\)& \(O_\eps(L_0^{-5/2+\eps})\)\\
\(R_5(x)=B_5(L)+O_\eps(L^{-7/4+\eps})\) under RH& \(O_\eps(L_0^{-11/4+\eps})\)\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Transfer of one sign.}
Let \(d_+=(-s_5)_+\), \(d_-=(s_5-s_1)_+\), and write \(d_\xi\) for the corresponding quantity when \(\xi=+1\) or \(-1\). Before taking absolute values, the proof of Proposition~\ref{pr:transfer} gives
\[
  \xi\bigl(R_5(X,2X)-T_5^{=}(L_0)\bigr)
   \ge -\frac{d_\xi(X)+C E_0}{f_1}.
\]
Suppose \(d_\xi(X)=o(L_0^{-11/4})\) for this sign alone. The negative part of the left side is \(o(L_0^{-7/4})\), since \(f_1\sim1/L_0\) and \(E_0=o(L_0^{-11/4})\). The dyadic averaging used for~\eqref{eq:real} has nonnegative weights. On the retained blocks \(L_0\asymp L\), and the cost of changing the argument of \(T_5^{=}\) is \(o(L^{-7/4})\). Thus
\[
 \bigl(-\xi(R_5(x)-T_5^{=}(L))\bigr)_+=o(L^{-7/4}).
\]
At \(x=\exp(L_Z)\), equation~\eqref{eq:trace} gives
\(T_5^{=}(L_Z)=D_5(Z)+o(L_Z^{-7/4})\). Proposition~\ref{pr:front} now yields
\[
 \limsup_{x\to\infty}\xi L^{7/4}\bigl(R_5(x)-B_5(L)\bigr)
 \ \ge\ \limsup_{Z\to\infty}\xi L_Z^{7/4}
       \bigl(D_5(Z)-B_5(L_Z)\bigr)>0.
\]
The bound for repetitions transfers positive excursions, and the bound for changes transfers negative ones. In particular \(\Delta_-=\max(d_+,d_-)=o(L_0^{-11/4})\) gives \(\Omega_\pm(L^{-7/4})\) about \(B_5(L)\), with no separate assumption on zeta zeros. HA suffices. The last row of Table~\ref{tab:suf} allows an error large enough to obscure these oscillations.

\paragraph{A conditional converse.}
Suppose \(\Delta_-(X)=O_\eps(L_0^{-11/4+\eps})\) for every \(\eps>0\). For either fixed sign \(\xi\), RH is then equivalent to the following assertion. For every \(\eps>0\), there is a constant \(C_\eps\) such that, for all sufficiently large \(x\),
\[
 \xi\bigl(R_5(x)-B_5(L)\bigr)\le C_\eps L^{-7/4+\eps}.
\]
Indeed the forward implication is in Table~\ref{tab:suf}. For the converse it is enough to assume the stated estimate for \(d_\xi\) alone. The lower bound for this sign and dyadic averaging give
\(\xi(T_5^{=}(L)-R_5(x))\le C'_\eps L^{-7/4+\eps}\) without RH. Adding the asserted upper bound and setting \(x=\exp(L_Z)\) gives the one-sided estimate of Proposition~\ref{pr:front} by~\eqref{eq:trace}. In the forward direction the analogous estimate on \(d_{-\xi}\) alone suffices, by applying the lower bound with sign \(-\xi\) and using~\eqref{eq:Uexp}.

\subsection{A uniform hypothesis for arbitrary patterns}\label{sec:HU}
For a set \(D\) of \(k\) shifts and a phase \(u\bmod q\), put
\[
 \Sd_{q,u}(D)=\delta^{-k}\Sd_q(D)
        \prod_{h\in D}\ind_{u+h\in\U}.
\]
\begin{hypothesis}[\(\mathrm{HU}_q\)]
For each fixed \(A>0\), uniformly for \(u\bmod q\), \(D\subset[1,A L_0 b_0]\cap\Z\) and \(1\le k=|D|\le A b_0\),
\[
 \sum_{\substack{X<n\le2X\\n\equiv u\bmod q}}
   \prod_{h\in D}\ind_{n+h\ \mathrm{prime}}
 =
 \frac{\Sd_{q,u}(D)}q\int_X^{2X}\frac{\dint y}{(\log y)^k}
 +O_{A,q}\big(X\exp(-b_0^3)\big).
\]
In the unmarked version, omit \(n\equiv u\bmod q\) and replace \(\Sd_{q,u}(D)/q\) by \(\Sd_1(D)\).
\end{hypothesis}

For \(D=\{h\}\) the coefficient is \(\ind_{u+h\in\U}/\ph(q)\). If \(u+h\notin\U\), the count vanishes for large \(X\). Otherwise, applying~\cite[Corollary~11.21, (11.37)]{MVbook} to \((X+h,2X+h]\) and shifting the integral gives an error
\(O_q(X\exp(-c_q\sqrt{L_0})+h)=o(X\exp(-b_0^3))\) for some \(c_q>0\). Already \(D=\{1,3\}\) in the unmarked version would give the Hardy--Littlewood asymptotic for twin primes.

\begin{proposition}[Transfer from uniform tuple estimates]\label{pr:hu}
Let \(\pi(x;q,\aares)\) count the primes \(p_n\le x\) for which \(p_{n+i-1}\equiv a_i\bmod q\), \(1\le i\le r\). Under \(\mathrm{HU}_q\),
\[
 \frac{\pi(x;q,\aares)}{\pi(x)}
 =\mathcal T_{\log x}(\aares)+
 O_{q,r}\!\left(\frac{(\log\log x)^{14}}{(\log x)^2}\right).
\]
For squarefree \(q\) the unmarked version of \(\mathrm{HU}_q\) suffices. Assuming also the Dirichlet GRH of Theorem~\ref{th:refined}, we obtain its expansion for prime frequencies with \(L=\log x\) and error \(O_{q,r,\eta}(\mathcal R_\eta(L))\) for every fixed \(\eta>0\). For the diagonal sum, the unmarked hypothesis and RH give, for every fixed \(q\ge3\) and \(\eta>0\),
\[
  \frac{\#\{p_n\le x:q\mid p_{n+1}-p_n\}}{\pi(x)}
       = B_q(L)+O_{q,\eta}(\mathcal R_\eta(L)).
\]
\end{proposition}
\begin{proof}
Take \(H\) dyadic in \([100m L_0 b_0,200m L_0 b_0]\). Compare the random subset of \([1,2H]\) formed by shifts \(h\) such that \(n+h\) is prime, with \(n\) uniform on the integers in \((X,2X]\), to the corresponding subset in the auxiliary model of Section~\ref{sec:cut}. In the marked comparison we use joint probabilities of a phase and containment of a set \(D\). If \(S\) is the auxiliary subset and \(u\) is a prescribed phase, then
\[
 \PP(\text{phase}=u,\ D\subseteq S\mid y)
  =\frac{1}{q(\log y)^k}\,\delta^{-k}\Sd_q^{(W)}(D)
       \prod_{h\in D}\ind_{u+h\in\U},\qquad k=|D|.
\]
The factor \(1/q\) is the probability of the phase under the translate in Section~\ref{sec:cut}. Averaging over \(y\) gives the probability to compare with the prime count divided by \(X\).

Choose \(K=\lceil B_0 b_0\rceil\) with \(B_0\log(B_0/(3\ee C_0))>10\), using the constant from Lemma~\ref{le:sieve} for the window of length \(2H\). Sum the absolute differences of the containment probabilities over sets of size at most \(K\) and, in the marked case, over phases. Multiplying the sum by the inversion factor \(3^K\) gives a bound of
\[
 \ll_q 3^K(2H+1)^{K+1}
 \big(\exp(-b_0^3)+K^2/W+X^{-1}\big)=o(L_0^{-10}).
\]
Here we may take \(A>\max(400m,B_0+1)\) in \(\mathrm{HU}_q\). In particular, the total cost of completing the Euler products, including the inversion factor, is bounded as in~\eqref{eq:trunc} by
\[
 3^K(2H+1)^{K+1}K^2/W
 =\exp\!\big(-\sqrt{L_0}+O(b_0^2)\big)=o(L_0^{-10}).
\] The term \(X^{-1}\) covers rounding for the phase of the empty set. For the auxiliary count \(N\) in the window, Lemma~\ref{le:sieve} gives \(3^K\E\binom NK\ll L_0^{-10}\) if \(B_0\) is large enough. Since \(\binom NK=\sum_{|D|=K}\ind_{D\subseteq S}\), the comparison at order \(K\) gives the same bound for the primes.

For \(|f|\le1\) on subsets of the window, Möbius inversion gives \(f(S)=\sum_{D\subseteq S}a_D\) with \(|a_D|\le2^{|D|}\). If \(N=|S|\ge K\), the error on truncating before \(K\) is at most
\[
 1+\sum_{j<K}2^j\binom Nj\le2\cdot3^K\binom NK
\]
since \(\binom Nj\le\binom NK\binom Kj\) for \(j<K\). The error vanishes for \(N<K\). When the phase is observed we apply the expansion separately at each phase. We obtain total variation distance \(O_q(L_0^{-10})\).

From the unmarked sites one can recover the phase modulo \(\operatorname{rad}(q)=\prod_{\ell\mid q}\ell\) with error probability \(O_q(L_0^{-4})\). For each \(\ell\mid q\) the class \(-n\bmod\ell\) is missing among the retained shifts. In the local model, except with probability \(O_q(L_0^{-4})\), each reduced class of \(n+h\bmod q\) contains at least \(\alpha H/(2m)\) small-sieve survivors in the second half, by~\eqref{eq:mom} with \(k=12\) and Markov's inequality. Indeed the exceptional probability is \(O_q(H^{-6}\alpha^{-12}b^{\gamma_{12}})\), which suffices for fixed \(q\). The probability of losing any such class under thinning is at most \(m\exp(-H/(2mL))\). Lemma~\ref{le:coupling} transfers the result to the auxiliary model. Uniqueness of the missing class for each \(\ell\) is observable from the unmarked set and therefore transfers by total variation. For actual primes the class \(-n\bmod\ell\) is necessarily missing for large \(X\). The Chinese remainder theorem now recovers \(n\bmod\operatorname{rad}(q)\), which determines \(n\bmod q\) for squarefree \(q\).

Consider the event that \(n+1\) begins the given pattern and all \(r\) sites lie in the window. If site \(1\) is retained but the next \(r-1\) retained sites do not all lie in the window, the second half contains fewer than \(r\) retained sites. The twelfth moment and the binomial tail bound give probability \(O_{q,r}(L_0^{-4})\) in the auxiliary model. Total variation transfers this bound to the prime window. Multiply probabilities by \(X\) and apply Theorem~\ref{th:pair} in the auxiliary model. Moving the start from \(n+1\) to \(n\) shifts the counting interval by one and costs at most two boundary terms. The number of starts of the pattern in \((X,2X]\) is therefore
\[
 \int_X^{2X}\mathcal T_{\log y}(\aares)\frac{\dint y}{\log y}
       +O_{q,r}(X L_0^{-3} b_0^{14}).
\]
By~\eqref{eq:derivK} and~\eqref{eq:mean}, \(\partial_L\mathcal T_L(\aares)=O_{q,r}((1+\log L)/L^2)\). The dyadic summation leading to~\eqref{eq:real} gives the first estimate. For the individual expansion apply Theorem~\ref{th:refined} to \(\mathcal T_{\log x}\), since \(L^{-2}(\log L)^{14}=o(L^{-7/4})\).

For the diagonal alone the unmarked law suffices for every fixed \(q\), including prime powers. The event that site 1 is retained and the first subsequent retained site in the window has distance divisible by \(q\) depends only on the subset. The preceding total variation and tail bounds apply without recovery of the phase. Evaluate the auxiliary probability by summing~\eqref{eq:C} over \((a,a)\) with \(a\in\U\) and multiplying by \(1/\log y\) for the start. The same dyadic summation and~\eqref{eq:trace} give \(T_q^{=}(L)+O_q(L^{-2}(\log L)^{14})\). Apply the continuous estimate of Section~\ref{sec:individual} with \(r=2\), \(e=0\). Primes dividing \(q\) affect at most \(O_q(1)\) starts.
\end{proof}

Summing the marked hypothesis over \(u\) gives the unmarked version, since the proportion of phases allowed by \(D\) is \(\prod_{\ell\mid q}(1-\nu_\ell(D)/\ell)\). To deduce HA, apply the unmarked estimate to \(D+1\) for each \(D=\{0,h\}\cup A\) in~\eqref{eq:ms}, enlarging the fixed window constant if needed. Translation preserves the singular series and changes the normalized count by at most \(2/X\) at the endpoints. Summing over the configurations gives
\(\Delta(X)\ll\exp(O(b_0^2))(\exp(-b_0^3)+2/X)=o(L_0^{-3})\).

Assume that the primes satisfy Jha's hypothesis \(\mathrm{HL}[\phi,\psi]\) with the specific parameters in~\cite[Definition~1.3, (1.12)--(1.13) and Theorem~1.4]{Jha}. The allowed shift range is \(\phi(X)=L_0\exp(\sqrt{b_0\log b_0}/\sqrt7)\) and the permitted cardinality is \(\psi(X)=\exp(\sqrt{b_0\log b_0})\). These eventually exceed \(A L_0 b_0\) and \(A b_0\) for each fixed \(A\). Subtracting the counts up to \(2X\) and \(X\) gives a normalized error \(O(\exp(-b_0\psi(X)))=o(\exp(-b_0^3))\), since \(\psi(X)/b_0^2\to\infty\). Thus Jha's hypothesis with these parameters implies the unmarked form of \(\mathrm{HU}_q\). For comparison with probabilistic models of primes, see Banks, Ford and Tao~\cite{BFT}.

\subsection{An aggregate criterion for fixed patterns}\label{sec:aggregate}

We return to the window and odd order of Section~\ref{sec:two}, allowing \(B_0\) to depend on \(q,r\). Fix \(q\ge3\), \(r\ge2\) and a family \(\mathcal C\subseteq\U^r\). Set \(\mathcal C^c=\U^r\setminus\mathcal C\) and
\(\mathcal T_L(\mathcal C)=\sum_{\aares\in\mathcal C}\mathcal T_L(\aares)\).
Let \(R_{\mathcal C}(X,2X)\) be the proportion of primes in \((X,2X]\) that begin \(r\) consecutive primes with residue pattern in \(\mathcal C\), without a restriction on their span. Count all increasing tuples in the window, weighting each by the number of ways to select \(k\) further interior primes. This gives
\[
 M_{\mathcal C,k}=\frac1X
 \sum_{\substack{p_1<\cdots<p_r\ \mathrm{prime},\ X<p_1\le 2X\\
                   p_r-p_1\le H,\ (p_i\bmod q)_{i=1}^r\in\mathcal C}}
 \binom{\pi(p_r)-\pi(p_1)-(r-1)}{k}.
\]
For each \(\mathbf h=(0=h_1<h_2<\cdots<h_r\le H)\), let \(A\) run over the \(k\)-element subsets of \(\{1,\ldots,h_r-1\}\setminus\{h_2,\ldots,h_{r-1}\}\) and put \(D=A\cup\{h_1,\ldots,h_r\}\). Using the phase weights of Section~\ref{sec:HU}, define
\[
 M^*_{\mathcal C,k}=
 \frac1{qX}\int_X^{2X}\frac{\dint y}{(\log y)^{r+k}}\,
 \sum_{\mathbf h,A}\ \sum_{\substack{u\bmod q\\
              ((u+h_i)\bmod q)_{i=1}^r\in\mathcal C}}
                  \Sd_{q,u}(D).
\]
Write \(\mathcal A_{\mathcal C}=\sum_{k=0}^J(-1)^k M_{\mathcal C,k}\), with the same convention for the starred sum. Put \(s_{\mathcal C}=\mathcal A_{\mathcal C}-\mathcal A^*_{\mathcal C}\) and
\(\Delta_{\mathcal C}=\max\{0,-s_{\mathcal C},-s_{\mathcal C^c}\}\).

\begin{proposition}[Transfer for a family of patterns]\label{pr:patterns}
For fixed \(q,r\), uniformly in \(\mathcal C\subseteq\U^r\),
\[
 R_{\mathcal C}(X,2X)
 =\mathcal T_{L_0}(\mathcal C)
 +O_{q,r}\bigl(L_0^{-2}b_0^{14}+L_0\Delta_{\mathcal C}\bigr).
\]
\end{proposition}
\begin{proof}
For each tuple, \(j=\pi(p_r)-\pi(p_1)-(r-1)\) counts the unselected interior primes. Its weight is one for \(j=0\) and \(-\binom{j-1}{J}\) otherwise. With \(f_1=(\pi(2X)-\pi(X))/X\) this gives
\[
  \mathcal A_{\mathcal C}\le f_1R_{\mathcal C}(X,2X)
      \le f_1-\mathcal A_{\mathcal C^c}.
\]
The two events exhaust all possible starts, since every prime in the tuple is a unit modulo \(q\) once \(X>q\).

The auxiliary translate has uniform phase modulo \(q\). Completing the Euler products as in~\eqref{eq:trunc} costs \(o(L_0^{-A_0})\) for any fixed \(A_0>0\), since there are at most \(\exp(O_{q,r}(b_0^2))\) choices and each involves \(r+k\) shifts. The truncation error per tuple is bounded by \(\binom{j}{J+1}\). If \(N\) counts retained sites in \([0,H]\), the total expected truncation error is at most
\[
  \binom{J+r-1}{r-2}\,\E_{\rm aux}\binom{N}{J+r+1}
  \le \binom{J+r-1}{r-2}\frac{(C_0b_0)^{J+r+1}}{(J+r+1)!}
  \ll_{q,r} L_0^{-4}.
\]
Indeed, the two extreme sites of the chosen subset are forced, and \(r-2\) of its \(J+r-1\) interior sites must be marked. The first factor grows polynomially in \(b_0\) for fixed \(r\), so Lemma~\ref{le:sieve} gives the stated saving for \(B_0\) sufficiently large.

Lemma~\ref{le:tail} removes the cutoff at \(H\) at a cost \(O_{q,r}(L_0^{-3}b_0^{10})\), including retention at the start. Theorem~\ref{th:pair} for the thinned model gives
\[
 \mathcal A^*_{\mathcal C}=\frac1X\int_X^{2X}
          \mathcal T_{\log y}(\mathcal C)\frac{\dint y}{\log y}
          +O_{q,r}(L_0^{-3}b_0^{14}).
\]
Set \(T=\mathcal T_{L_0}(\mathcal C)\) and \(E_0=L_0^{-3}b_0^{14}\). Each projected matrix has zero row sums, so \(\mathcal T_{L_0}(\U^r)=1\) exactly. Replacing \(\log y\) by \(L_0\) in \(\mathcal T\) using~\eqref{eq:mean}--\eqref{eq:derivK} and applying the prime number theorem gives
\[
 \mathcal A^*_{\mathcal C}=f_1T+O_{q,r}(E_0),\qquad
 \mathcal A^*_{\mathcal C^c}=f_1(1-T)+O_{q,r}(E_0).
\]
Subtract \(f_1 T\) from the two bounds for \(f_1R_{\mathcal C}\). The lower bound becomes \(s_{\mathcal C}+O_{q,r}(E_0)\), and the upper bound becomes \(-s_{\mathcal C^c}+O_{q,r}(E_0)\). Division by \(f_1\sim1/L_0\) proves the assertion.
\end{proof}

\paragraph{Width of the bounds.}
The width \(Q_r=f_1-\mathcal A_{\mathcal C}-\mathcal A_{\mathcal C^c}\) is independent of the family. With \(n_p=\pi(p+H)-\pi(p)\) and empty sums interpreted as zero, it equals
\[
 Q_r=\frac1X\sum_{X<p\le2X}
 \left(\ind_{n_p<r-1}+
 \sum_{j=J+1}^{n_p-r+1}
      \binom{j+r-2}{r-2}\binom{j-1}{J}\right).
\]
Indeed, if \(n_p<r-1\) the start is lost. Otherwise one tuple is consecutive. When the last selected prime has rank \(j+r-1\) after \(p\), there are \(\binom{j+r-2}{r-2}\) choices of the other interior marks. Multiplication by the loss for that \(j\) gives the formula. Thus the two contributions come from \(n_p<r-1\) and \(n_p\ge J+r\). At \(r=2\) this is~\eqref{eq:N}.

The equivalence in Section~\ref{sec:cut} extends to every family. Write \(R=R_{\mathcal C}(X,2X)\), \(T=\mathcal T_{L_0}(\mathcal C)\) and \(E_0=L_0^{-3}b_0^{14}\). Each endpoint of the interval for \(f_1R\) is at distance at most \(Q_r\) from \(f_1R\). Subtracting the model terms in the proof above therefore gives
\[
 \Delta_{\mathcal C}\le f_1|R-T|+Q_r+O_{q,r}(E_0),\qquad
 Q_r=-s_{\mathcal C}-s_{\mathcal C^c}+O_{q,r}(E_0)
     \le 2\Delta_{\mathcal C}+O_{q,r}(E_0).
\]
Since \(Q_r\ge0\), the same maximum identity as in Section~\ref{sec:cut} gives
\[
  2\Delta_{\mathcal C}=Q_r+|s_{\mathcal C}-s_{\mathcal C^c}|+O_{q,r}(E_0).
\]
Together with Proposition~\ref{pr:patterns}, the bounds above imply that, for \(0\le a<2\),
\[
 \Delta_{\mathcal C}=o(L_0^{-1-a})
 \quad\Longleftrightarrow\quad
 R-T=o(L_0^{-a})\ \ \text{and}\ \ Q_r=o(L_0^{-1-a}).
\]
The restriction \(a<2\) ensures \(E_0=o(L_0^{-1-a})\). For fixed \(r\), changing the family can affect the imbalance \(s_{\mathcal C}-s_{\mathcal C^c}\) but leaves \(Q_r\) unchanged.

Proposition~\ref{pr:patterns} itself requires no hypothesis on zeros. Assume now the Dirichlet GRH of Theorem~\ref{th:refined}. For fixed \(\eta>0\), the bound \(\Delta_{\mathcal C}\ll_{q,r,\eta}\mathcal R_\eta(L_0)/L_0\) suffices to transfer the error \(O_{q,r,\eta}(\mathcal R_\eta(L_0))\) to \(R_{\mathcal C}(X,2X)\). Indeed, apply Proposition~\ref{pr:patterns} and sum the expansion of Theorem~\ref{th:refined} over \(\mathcal C\) at \(L=L_0\). The weaker assumption \(\Delta_{\mathcal C}\ll_{q,r,\eps}L_0^{-11/4+\eps}\) for every \(\eps>0\) gives error \(O_{q,r,\eps}(L_0^{-7/4+\eps})\).

\paragraph{Patterns determined by differences.} We drop the GRH assumption.
If membership in \(\mathcal C\) depends only on the differences \(a_i-a_1\bmod q\) among unit tuples, then the shifts alone decide acceptance on all allowed phases. On accepted tuples the factor \(q^{-1}\sum_u\Sd_{q,u}(D)\) reduces to \(\Sd_1(D)\). For \(r=2\), \(q=5\) and \(\mathcal C=\{(a,a):a\in\U\}\) one recovers \(\Delta_{\mathcal C}=\Delta_-\) with the same \(H,J\) as in Section~\ref{sec:two}.

\paragraph{Constant blocks and maximal runs.}
For \(e=0,1,2\), let \(\mathcal C_e\subseteq\U^{r+e}\) consist of the unit tuples of the respective forms
\[
 (a,\ldots,a),\qquad (c,a,\ldots,a),\qquad (c,a,\ldots,a,d),
\]
with \(r\) copies of \(a\) and each displayed neighbor different from \(a\). Apply Proposition~\ref{pr:patterns} with length \(r+e\) and take complements in \(\U^{r+e}\). Membership depends only on differences. For \(e>0\) the first prime of the tuple immediately precedes the run. Counting instead by the first prime of the run changes the count in \((X,2X]\) by at most two.

Summing \(\mathcal T_L\) over an unrestricted end position removes that position, since the projected matrices have zero row and column sums. Thus inclusion--exclusion as in~\eqref{eq:maximal} gives \(\mathcal T_L(\mathcal C_e)=T_{q,r}^{[e]}(L)\) for every real \(L>0\).

Suppose that \(\Delta_{\mathcal C_e}=O_{q,r,\eps}(L_0^{-11/4+\eps})\) for every \(\eps>0\). Combining Proposition~\ref{pr:patterns} with the contour estimate under RH gives
\[
 R_{\mathcal C_e}(X,2X)=B_{q,r}^{[e]}(L_0)+O_{q,r,\eps}(L_0^{-7/4+\eps}).
\]
Conversely, under the same discrepancy hypothesis, a one-sided bound of this order for every \(\eps>0\) and one fixed sign implies RH when \(5\mid q\), and part~2 of Proposition~\ref{pr:criterion} otherwise. Indeed take \(X=\lceil\exp(L)\rceil\) at the primorial values of \(L\). Then \(L_0=L+O(\ee^{-L})\), and the change is negligible by~\eqref{eq:derivK} and the formula for \(B_{q,r}^{[e]}\). Proposition~\ref{pr:patterns} and~\eqref{eq:runT} transfer the one-sided bound back to \(R_{q,r}^{[e]}\). With the stronger assumption \(\Delta_{\mathcal C_e}=o(L_0^{-11/4})\), the same comparison transfers both oscillations, without an assumption on zeta zeros.

\section{Numerical comparisons}\label{sec:datos}

For complete cycles the benchmarks are the pair sum~\eqref{eq:diag} and its expansion~\eqref{eq:B5}. For primes we compare the full repetition rate with the mean of~\eqref{eq:B5}, then impose a gap cutoff on both the data and the inclusion--exclusion calculation. The distinction matters because a small error after inversion may conceal much larger errors at individual orders.

\subsection{Complete cycles through the primorial of 29}

Write \(y_i\) for the survivors in increasing order and extend the sequence by \(y_{i+\ph(P_Z)}=y_i+P_Z\). For \(Z\ge5\), let \(C_j(Z)\) count indices in one period with \(5\mid y_{i+j}-y_i\). Then \(D_5(Z)=C_1(Z)/\ph(P_Z)\). Table~\ref{tab:ciclos} includes the transition from the last point to the first point in the next period.

\begin{table}[!htbp]\centering\small
\caption{Repetitions modulo five in complete cycles and two approximations.}\label{tab:ciclos}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
\(Z\)& \(\ph(P_Z)\)& \(C_1(Z)\)& \(L\)& \(D_5(Z)\)& \(T_5^{=}(L)\)& \(B_5(L)\)\\
\midrule
5 & 8 & 0 & 3.7500 & 0.000000 & 0.135353 & 0.094981\\
7 & 48 & 2 & 4.3750 & 0.041667 & 0.136553 & 0.103913\\
11 & 480 & 30 & 4.8125 & 0.062500 & 0.138062 & 0.109767\\
13 & 5\,760 & 438 & 5.2135 & 0.076042 & 0.139725 & 0.114797\\
17 & 92\,160 & 7\,758 & 5.5394 & 0.084180 & 0.141201 & 0.118646\\
19 & 1\,658\,880 & 149\,990 & 5.8471 & 0.090416 & 0.142662 & 0.122092\\
23 & 36\,495\,360 & 3\,465\,526 & 6.1129 & 0.094958 & 0.143957 & 0.124926\\
29 & 1\,021\,870\,080 & 100\,398\,794 & 6.3312 & 0.098250 & 0.145036 & 0.127160\\
\bottomrule
\end{tabular*}
\end{table}

A recurrence gives a second count. Let \(p\) be the next prime after the sieve cutoff. If the largest gap in the previous cycle is less than \(2p\), then
\begin{equation}\label{eq:lift}
 C_1(p)=(p-2)C_1(Z)+C_2(Z).
\end{equation}
Among the \(p\) copies of the old period, each position disappears exactly once when we sieve by \(p\). Two neighbors cannot disappear together, since distinct odd multiples of \(p\) are at least \(2p\) apart. Each neighboring pair survives in \(p-2\) copies. Each deleted point creates one link between its two neighbors and every such link arises once. As \(5\mid P_Z\), the copies preserve the labels. This proves~\eqref{eq:lift}.

For \(Z=23\) the largest gap is \(40\) and \(C_2(23)=6\,829\,592\). Hence
\[
 27\cdot3\,465\,526+6\,829\,592=100\,398\,794,
\]
in agreement with a direct traversal of the cycle of \(29\#\).

To evaluate \(G\) we used \(S_5(h)=0\) for odd \(h\) and, for even \(h\),
\[
 S_5(h)=\frac{32}{15}
 \prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
 \prod_{\substack{\ell\mid h\\\ell\ne2,5}}\frac{\ell-1}{\ell-2}.
\]
Using \(S_5(h)\le h\), the error from truncating the weighted gap sum before multiplication by \(15/(64L)\) is at most \(4\sum_{h>800}h\ee^{-h/L}<3\cdot10^{-51}\) throughout Table~\ref{tab:ciclos}. The direct sum with weight \(5\ind_{5\mid h}-1\) and the difference in~\eqref{eq:GU} agree to within \(10^{-36}\).

Even with over a billion survivors, the last cycle has mean gap only \(6.33\). There the pair approximation exceeds the exact frequency by \(4.68\) percentage points, and the two-term expansion exceeds it by \(2.89\) points. In all eight cycles \(B_5\) is closer to the observed value than \(T_5^{=}\). This ordering is a feature of these small values of \(L\).

\paragraph{Longer blocks and exact lengths.}
In~\eqref{eq:lift}, \(C_2(Z)\) counts triples whose endpoints agree modulo five, regardless of the middle residue. A constant triple requires all three residues to agree. Table~\ref{tab:runs} distinguishes constant blocks from maximal runs. We counted blocks by a segmented sieve and, independently, maximal runs by listing the units modulo \(17\#\) in successive translates and removing multiples of \(19,23,29\). The cut at the end of the period splits no run, since the last and first residues are \(4\) and \(1\).

\begin{table}[!htbp]\centering\small
\caption{Constant residues modulo five in the complete cycle of \(29\#\).}\label{tab:runs}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
\(r\)& Blocks & Maximal runs & \(D_{5,r}\)& \(T_{5,r}^{[0]}(L)\)& \(B_{5,r}(L)\)\\
\midrule
2 & 100\,398\,794 & 99\,254\,288 & \(0.09825006\) & \(0.14503574\) & \(0.12716049\)\\
3 & 591\,816 & 513\,568 & \(0.00057915\) & \(-0.00836745\) & \(-0.01372731\)\\
4 & 39\,126 & 39\,118 & \(0.00003829\) & \(-0.01567710\) & \(-0.01666213\)\\
5 & 4 & 4 & \(3.9144\cdot10^{-9}\) & \(-0.00762379\) & \(-0.00778160\)\\
\bottomrule
\end{tabular*}
\tabnote{The two counts are \(\ph(P_{29})D_{5,r}\) and \(\ph(P_{29})D_{5,r}^{[2]}\). The final two columns approximate the frequency of all constant blocks, including overlapping ones.}
\end{table}

For example,~\eqref{eq:maximal} gives \(591\,816-2\cdot39\,126+4=513\,568\) maximal runs of length three. The longest runs have length five. We evaluated~\eqref{eq:runT} using the two sums defining \(G_{5,r}\) and the equivalent single sum from the local identity for \(S_1\) in Section~\ref{sec:cinco}, truncating at \(h=800\). At \(L=6.3312\ldots\) both approximations are negative for \(r=3,4,5\). They are asymptotic expressions and need not lie in \([0,1]\) at a finite sieve level.

\subsection{Prime counts in a fixed window}

We consider starting primes in the intervals
\[
 R=[5\cdot10^7,10^8),\quad A=[10^9,2\cdot10^9),\quad
 B=[10^{12},10^{12}+10^9).
\]
The next prime may lie outside the interval. Interval \(R\) motivated the calculation. We kept the cutoff \(H=120\) unchanged in \(A\) and \(B\). For a general interval \([a,b)\), replace the normalization \(X\) in~\eqref{eq:m}--\eqref{eq:ms} by \(b-a\) and use the corresponding summation and integration limits. For related computations see Brent~\cite[(12), p.~317, and Table~1, p.~320]{Brent} and Sulaiman~\cite[Sect.~5, pp.~4--6]{Sulaiman}.

Let \(N_{d,j}\) count prime pairs with gap \(1\le h\le120\), \(d\mid h\), and exactly \(j\) interior primes. Finite binomial inversion gives
\[
 (b-a)M_{d,k}=\sum_{j\ge k}\binom jk N_{d,j},
 \qquad
 (b-a)\sum_{k\ge0}(-1)^k M_{d,k}=N_{d,0}.
\]
Apply the same alternating sum to \(M^*_{d,k}\). The ratio of the resulting quantities for \(d=5\) and \(d=1\) estimates the proportion of repetitions conditional on the gap being at most \(120\).

\paragraph{Enumeration.}
Starting from \(\{0\}\), append increasing positive even shifts up to \(120\). Discard a branch as soon as it covers every residue class of some prime. No superset can then be admissible. For \(D\) of cardinality \(r\) and maximum \(h>0\), accumulate by \((r,h)\) the integer weights
\[
 W(D)=\prod_{3\le\ell\le60}(\ell-\nu_\ell(D)).
\]
Every prime \(\ell>60\) sees distinct residues, since the nonzero half-differences have absolute value at most \(60\). Thus
\[
 \Sd_1(D)=2^{r-1}W(D)
 \prod_{3\le\ell\le60}\frac{(1-1/\ell)^{-r}}{\ell}
 \prod_{\ell>60}(1-r/\ell)(1-1/\ell)^{-r}.
\]
There are \(6\,822\,347\,025\) admissible sets with \(h>0\), of maximum cardinality \(27\). Orders \(0\le k\le25\) exhaust the inversion. Even summing the upper bound \(\prod_{3\le\ell\le60}(\ell-1)\) once per set gives a number less than \(2^{101}\). The integer sums use 128-bit arithmetic.

\paragraph{Precision.}
For \(\ell>600\) the logarithm of the remaining product is evaluated using the prime zeta function. In
\[
 \sum_{j\ge2}\frac{r-r^j}{j}\sum_{\ell>600}\ell^{-j}
\]
we retain terms through \(j=26\). Replacing primes by all integers and applying the integral bound gives a tail of at most
\[
 \frac{r^{27}}{27\cdot26\cdot600^{26}(1-r/600)}<4\cdot10^{-37}
 \qquad(r\le27).
\]
This bound concerns series truncation only. The floating-point computations and numerical integrals were performed without interval certification.

\begin{table}[htbp]\centering\small
\caption{Consecutive prime pairs with gap at most \(120\).}\label{tab:primos}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Interval & Starts & Repetitions & Observed & Predicted & Diff.\ (pp)\\
\midrule
R & 2\,759\,454 & 481\,164 & 0.174369 & 0.174680 & \(+0.03104\)\\
A & 47\,313\,996 & 8\,674\,080 & 0.183330 & 0.183307 & \(-0.00229\)\\
B & 35\,908\,749 & 7\,053\,875 & 0.196439 & 0.196345 & \(-0.00941\)\\
\bottomrule
\end{tabular*}
\tabnote{Both proportions use the same gap cutoff. The difference is prediction minus observation in percentage points, computed before rounding.}
\end{table}

\paragraph{Cancellation.}
Table~\ref{tab:errores} uses prediction minus observation, in counts. Thus \(E_k=(b-a)(M^*_{5,k}-M_{5,k})=-(b-a)e_{5,k}\), with \(e_{5,k}\) as in Section~\ref{sec:two}. Write \(\epsilon_d=(b-a)\sum_k(-1)^k(M^*_{d,k}-M_{d,k})\) for the count error at \(d=1,5\). For the observed proportion \(p=N_{5,0}/N_{1,0}\) in Table~\ref{tab:primos}, the predicted proportion \(\widehat p\) satisfies
\[
 \widehat p-p=\frac{\epsilon_5-p\,\epsilon_1}{N_{1,0}+\epsilon_1}.
\]
Thus \(\sum_k(-1)^k E_k=\epsilon_5\) concerns the numerator alone. The last two columns of Table~\ref{tab:errores} compare the observed frequency over all gaps with the average of~\eqref{eq:B5} weighted by \(\dint t/\log t\).

\begin{table}[htbp]\centering\small
\caption{Errors for \(d=5\) in the window and frequencies without a cutoff.}\label{tab:errores}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Interval & \(\sum |E_k|\) & \(\sum(-1)^k E_k\) & \(h>120\) & Observed & Mean of \(B_5\)\\
\midrule
R & 1\,012\,974.66 & \(+911.50\) & 867 & 0.174365 & 0.185293\\
A & 615\,856.06 & \(-849.01\) & 60\,757 & 0.183330 & 0.191759\\
B & 482\,140.43 & \(-3\,567.02\) & 282\,242 & 0.196444 & 0.201857\\
\bottomrule
\end{tabular*}
\tabnote{The column \(h>120\) counts all starts excluded by the cutoff, regardless of residue. The two error columns refer only to pairs in the window.}
\end{table}

In \(R\), removing the cutoff raises the number of repetitions from \(481\,164\) to \(481\,302\). Within the window, inversion reduces an absolute error sum of \(1\,012\,974.66\) to a net error of \(911.50\) repetitions. Hypothesis HA concerns the sum of absolute errors as both \(H\) and \(K\) grow. The net error at \(H=120\) cannot establish it.

\paragraph{An exact check of the truncation.}
For an illustration of~\eqref{eq:N}, take \(J=15\) and \(H=120\). In \(R\) the two bounds in units of counts are \(481\,159\) and \(482\,035\), enclosing \(481\,302\). Of the width \(876\), empty windows account for \(867\) and the binomial term for \(9\). The corresponding decompositions in \(A\) and \(B\) are \(60\,757+3\) and \(282\,242+0\). The program \texttt{bonferroni.py} checks these bounds and their widths at every odd order through 25.

For triples at the same \(H,J\), the width in \(R\) rises to \(9\,981\). Every lost start has fewer than two subsequent primes in the window. The dense-window contribution vanishes. We checked the formula for \(Q_r\) in Section~\ref{sec:aggregate} against the total alternating count at all 13 odd orders through 25, for \(2\le r\le5\) and all three intervals. The test uses the empirical distribution of \(n_p\) in each interval.

\paragraph{Unrestricted triples.}
With no gap cutoff, the numbers of starts followed by two further primes of the same residue modulo five in \(R,A,B\) are respectively \(75\,097\), \(1\,450\,701\) and \(1\,312\,186\). Only the starting prime is required to lie in the interval. The frequencies \(0.027206,0.030622,0.036257\) exceed the respective means \(0.024970,0.028938,0.035035\) of \(B_{5,3}(\log t)\) with weight \(\dint t/\log t\). For pairs the observed frequencies lie below the predictions in all three intervals.

\subsection{Prime divisors of the predecessors in interval R}
Returning to the question in Section~\ref{sec:intro}, set \(q=\prod_{3\le\ell\le u}\ell\). For each prime \(p_n\in R\) put \(X_n=\omega_q(p_n-1)\) and \(Y_n^*=\omega_q(p_{n+1}-1)\), without imposing a gap cutoff. With \(N=2\,760\,321\) starts we compute exactly
\[
 \widehat{\gamma}_q=\frac{N\sum_n X_nY_n^*-(\sum_n X_n)(\sum_n Y_n^*)}{N^2}.
\]
We compare this quantity with the main term of~\eqref{eq:omega} at \(L=\log t\), averaged over \(R\) with weight \(\dint t/\log t\) and divided by the total mass of this weight. Applying the formula to primes presupposes the transfer of Section~\ref{sec:HU} or a sufficient pair estimate.

\begin{table}[htbp]\centering\small
\caption{Covariance of truncated counts of distinct prime divisors.}\label{tab:omega}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
\(u\) & \(q\) & \(\widehat{\gamma}_q\) & Mean prediction & Observed minus mean\\
\midrule
3  & 3          & \(-0.029439\) & \(-0.025095\) & \(-0.004344\)\\
5  & 15         & \(-0.043547\) & \(-0.041272\) & \(-0.002275\)\\
7  & 105        & \(-0.050064\) & \(-0.051964\) & \(+0.001900\)\\
11 & 1\,155     & \(-0.053899\) & \(-0.057770\) & \(+0.003871\)\\
13 & 15\,015    & \(-0.056160\) & \(-0.062345\) & \(+0.006185\)\\
\bottomrule
\end{tabular*}
\end{table}

All five empirical covariances in Table~\ref{tab:omega} are negative. The difference from the prediction changes sign between \(u=5\) and \(u=7\). All rows use the same starting primes and nested sets of divisors, so the five comparisons are dependent.

\subsection{Scale of the first residue}\label{sec:firstzero}

We compare a single pair of poles in~\eqref{eq:mel} with the continuous kernel \(H_5\). As in Theorem~\ref{th:runs}, let \(\rho_1\) be the simple zero of least positive ordinate and put \(s_{\rho_1}=\rho_1/2-1\). The formula in Proposition~\ref{pr:front} gives
\[
 |E_5(s_{\rho_1})|\simeq 3.0103,\qquad
 |C_{\rho_1}|\simeq 1.3984\cdot10^{-4},\qquad
 \frac{15}{64}|C_{\rho_1}|\simeq 3.2775\cdot10^{-5}.
\]
For \(u=10^5\), the two residues of \(\mathcal M(s)u^s\) at \(s_{\rho_1},\overline{s_{\rho_1}}\) sum to \(2\re(C_{\rho_1}u^{s_{\rho_1}})\simeq4.965\cdot10^{-8}\), about \(0.033\%\) of \(H_5(u)\simeq1.50169\cdot10^{-4}\). The comparison is local to this value of \(u\). We evaluate \(H_5\) directly at a real argument, without a sum over all zeros or a census of a cycle of that mean gap.

The program \texttt{residue5.py} computes \(H_5\) both by summing over \(h\le50u\) and by summing the geometric series for each divisor in the proof of Lemma~\ref{le:weight}, up to divisor \(25u\). For the Euler product we extract
\(\prod_{k=1}^4\zeta(1+k(s_{\rho_1}+1))^{2(-1)^{k+1}}\)
and evaluate the remaining factors up to \(10^6\). The code gives a bound for the omitted logarithmic tail and a check by local contour integration. The reported decimals are numerical approximations.

\paragraph{Residues for runs.}
Let \(\mathcal M_{q,r}^{[e]}\) be~\eqref{eq:runmellin} with \(W_r\) replaced by \(W_r^{[e]}\), where \(W_r^{[0]}=W_r\). Its residue at \(s_{\rho_1}\) is
\[
 C_{q,r}^{[e]}=
 \frac{W_r^{[e]}(s_{\rho_1})\Gamma(s_{\rho_1})\zeta(s_{\rho_1})\zeta(s_{\rho_1}+1)}
      {2\zeta'(\rho_1)}
 \big(q^{1-s_{\rho_1}}E_q(s_{\rho_1})-E_1(s_{\rho_1})\big).
\]
Table~\ref{tab:runres} includes both cancellations at zero from Section~\ref{sec:maximal}. For each sign the proof of Theorem~\ref{th:runs} bounds the limsup below by \(m^{1-r}|C_{q,r}^{[e]}|\). Table~\ref{tab:runres} multiplies this bound and both components of the residue by \(10^4\). For \(q=5\) and \(r=2\), \(C_{5,2}^{[0]}=(15/16)C_{\rho_1}\).

\begin{table}[!htbp]\centering\small
\caption{Residues at \(s_{\rho_1}\) for blocks and runs. Here \(C=C_{q,r}^{[e]}\).}\label{tab:runres}
\begin{tabular*}{.90\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
\(q\)& \(r\)& \(e\)& \(10^4\re C\)& \(10^4\operatorname{Im} C\)& \(10^4 m^{1-r}|C|\)\\
\midrule
3 & 2 & 1 & \(-0.83137\) & \(-1.02861\) & \(0.66129\)\\
3 & 3 & 2 & \(-1.23228\) & \(-7.10080\) & \(1.80173\)\\
4 & 2 & 1 & \(1.65709\) & \(-0.03601\) & \(0.82874\)\\
4 & 3 & 2 & \(7.98528\) & \(4.22028\) & \(2.25798\)\\
5 & 2 & 0 & \(1.21989\) & \(0.48019\) & \(0.32775\)\\
5 & 3 & 0 & \(-1.86878\) & \(9.22166\) & \(0.58807\)\\
5 & 3 & 2 & \(12.57171\) & \(2.48416\) & \(0.80092\)\\
\bottomrule
\end{tabular*}
\tabnote{The cases \(e=0,1,2\) count constant blocks, starts of runs of length at least \(r\), and starts of runs of length exactly \(r\), respectively. The same values hold for \(q=6\) as for \(q=3\), since \(E_3(s)=2^{1-s}E_6(s)\) and \(\ph(3)=\ph(6)\).}
\end{table}

The program \texttt{run\_residues.py} uses an accelerated Euler product and checks the result by averaging \(z\mathcal M_{q,r}^{[e]}(s_{\rho_1}+z)\) on circles using~\eqref{eq:E} and finite sums over separations. For the two choices of (radius, nodes, prime cutoff), \((0.02,16,10^5)\) and \((0.01,32,3\cdot10^5)\), the relative differences from the derivative formula were below \(8\cdot10^{-7}\) in all ten cases. These comprise the seven rows of Table~\ref{tab:runres} and the three additional triples \((q,r,e)=(6,2,1),(6,3,2),(15,3,2)\).

\begin{samepage}
\subsection{Data, code and reproducibility}
The ancillary files contain integer counts and Python and C++ programs. For Hexagon, the original text, shell and C++ files are supplied in a JSON bundle. Run \texttt{python3 anc/restore\_files.py} first to recover these files. See \texttt{anc/README.txt} for reproduction instructions and \texttt{anc/verification.md} for the tests of Lemmas~\ref{le:boxes} and~\ref{le:triple}, the exact comparison with LOS~\cite[(2.21)]{LOS} for \(37\,700\) ordered pairs, and the independent census of \(R\). No parameter was fitted to the observed frequencies. The finite checks do not establish the asymptotic estimates.
\par\end{samepage}

\section{Further questions}\label{sec:fin}

Can one control the loss \(Q\) in~\eqref{eq:N} and the imbalance \(2s_5-s_1\) for primes as \(H\) and \(J\) grow? Bounds of order \(o((\log X)^{-2})\) for both give the two corrections modulo five. Bounds of order \(o((\log X)^{-11/4})\) transfer the oscillations. For families of length \(r\), the loss \(Q_r\) depends only on the distribution of the counts in \((p,p+H]\). The imbalance also depends on the family.

The estimate in Section~\ref{sec:individual} still has a growing factor multiplying \(L^{-7/4}\). For the sum over constant blocks in Theorem~\ref{th:runs}, do RH and simplicity suffice for an error of \(O_{q,r}(L^{-7/4})\)? For \(5\nmid q\), can one exclude cancellation on \(\mathcal L_5\) directly in Proposition~\ref{pr:criterion}, without invoking RH?

Finally, the covariance in~\eqref{eq:omega} is asymptotic for fixed \(q\) containing an odd prime factor. If \(q\) is the product of the odd primes up to \(u\), how rapidly may \(u\) grow with \(L\) while the same asymptotic remains valid?

\begingroup\fontsize{9}{10.5}\selectfont
\paragraph*{Declaration of generative AI use.}
The author conceived and developed this investigation from an initial study of the divisibility properties of \(n-1\), which led to the exploration of the connection between coprimality and the residue biases conjectured by Lemke Oliver and Soundararajan. ChatGPT (OpenAI) was used extensively in the development of the mathematical arguments, literature review, proof construction and checking, computational implementation, and preparation of the manuscript.

The author has reviewed the overall mathematical strategy and the numerical evidence but has not independently verified every technical step of the proofs without AI assistance. Although extensive AI-assisted checks and numerical tests have been carried out, these do not constitute independent mathematical validation. The manuscript is made available as a preprint to facilitate critical examination by the mathematical community.

The author takes full responsibility for its contents and welcomes corrections and independent verification.

\par\endgroup
\clearpage
\pdfbookmark[1]{References}{references}

\end{document}